\pdfoutput=1
\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=6pt]{caption}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,urlcolor=blue!55!black,citecolor=blue!55!black,linkcolor=blue!55!black]{hyperref}
\definecolor{pqInk}{RGB}{32,53,78}
\definecolor{pqBlue}{RGB}{192,224,244}
\definecolor{pqTeal}{RGB}{32,118,111}
\definecolor{pqAmber}{RGB}{149,67,17}
\hypersetup{
  pdftitle={Peaceable Queens on Even Squares},
  pdfauthor={Jason Davies},
  pdfsubject={Extremal combinatorics and computer-assisted proof}
}

\setlist{itemsep=2pt,parsep=0pt,topsep=5pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\Pr}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\fl}[1]{\lfloor #1 \rfloor}
\newcommand{\ce}[1]{\lceil #1 \rceil}
\newcommand{\maj}{\operatorname{maj}}

\title{\textbf{Peaceable Queens on Even Squares}}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\texttt{jason@jasondavies.com}}}}
\date{16 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}\vspace{.65em}
    \ifx\@author\@empty\else{\large\@author\par}\medskip\fi
    {\large \@date\par}
  \end{center}\vspace{.4em}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Let $a(n)$ be the largest common size of two armies of queens on an ordinary
$n\times n$ board with no attacks between colours. We prove
\[
 a(n)=\left\lfloor\frac{7n^2}{48}\right\rfloor
 \qquad(n\ \text{even},\ n\ge19\,800\,000\,000).
\]
We classify the optima and determine their maximum area of disagreement
with the nearest Ainley construction. The labelled count is constant in
three even residues modulo twelve. In the other three a surplus queen
gives quadratically many choices for deletion.

Within a one per cent neighbourhood of the Ainley row and column
colours, the upper bound and local census hold at every even size.
A prefix bound for each diagonal parity leads to 580 templates, or
290 rules modulo twelve. The local counts agree with the eventual
formulas from side 696, a sharp threshold. Stability on multiples of
twelve from Paper~I brings all sufficiently large optima into this
neighbourhood.

The local result and two further bounds are independent of Paper~I.
Oppositely coloured row halves suffice at every even size, with arbitrary
columns. For balanced rows and columns, quadratic stability on 42 diagonal
slots and symmetric border cancellation give the bound from side
$6\,228\,000$.
\end{abstract}

\noindent\textbf{Verification and scope.}
The proof is computer-assisted, with a partial Lean~4.37.0 formalisation.
The text supplies the geometry and analysis. External C++ and Python
programs check integer and rational comparisons. Lean verifies algebraic
deductions and threshold arithmetic with the external comparison
inequalities as explicit hypotheses. There is no end-to-end Lean proof.

\noindent\textbf{AI transparency statement.} AI assisted with the arguments, certificates,
Lean proofs and writing under the author's direction. See the declaration at the end.

\section{The even squares}\label{sec:results}

Two armies are \emph{peaceable} if no row, column or diagonal contains both
colours. Let $m$ be the smaller army size and $a(n)$ its maximum on side $n$.
Let $b(n)$ be the largest army size against $a(n)$ queens. The sequences are
OEIS~A250000 and A308632 respectively~\cite{OEIS_A250000,OEIS_A308632}. Put
\[
 \gamma=7/48,\qquad T=\fl{\gamma n^2},\qquad g(n)=b(n)-a(n).
\]
Here $g(n)$ is the \emph{aggressor gap}. An \emph{optimal placement} has $a(n)$
queens of each colour. Squares and colours are labelled.

\begin{theorem}[Value, gap and enumeration]\label{thm:main}
For even $n\ge2$ let $r=n\bmod12$. For $n\ge N_r$ in Table~\ref{tab:counts},
$a(n)=T$ and the table gives the gap and number of optimal placements. Thus
$a(n)=T$ for every even $n\ge19\,800\,000\,000$. For $12\mid n$ the value and
gap hold at every positive size.
\end{theorem}

A \emph{completion} colours each line consistently with its occupants.
Call the rows and columns the two \emph{axes} and each family of parallel
diagonals a \emph{pencil}.

\begin{table}[!htb]
\centering
\caption{Sufficient thresholds and labelled counts. The middle three
columns count axis pairs and templates in one orientation, with white
agreements first. The counts for $(T,T+1)$ and $(T+1,T)$ coincide.}
\label{tab:counts}
\small
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$r$ & $N_r$ & Axes & $(T,T)$ & $(T+1,T)$ & $g(n)$ & Placements\\
\midrule
0 & $72\,000$ & 1 & 4 & 0 & 0 & $32$\\
2 & $6\,600\,000\,002$ & 28 & 80 & 8 & 1 & $640+128(T+1)$\\
4 & $13\,200\,000\,004$ & 17 & 32 & 0 & 0 & $256$\\
6 & $19\,800\,000\,006$ & 8 & 20 & 0 & 0 & $160$\\
8 & $17\,999\,999\,996$ & 15 & 34 & 1 & 1 & $272+16(T+1)$\\
10 & $8\,999\,999\,998$ & 30 & 94 & 4 & 1 & $752+64(T+1)$\\
\bottomrule
\end{tabular}
\end{table}

A cell is an \emph{agreement} if its four lines have the same colour.
Every queen occupies an agreement, and we can fill all agreements at once.

In Ainley's construction~\cite[Fig.~28(A)]{Ainley1977} each colour occupies two
pentagons of combined area $\gamma n^2$. In our reference orientation the white
lines occupy the first half of the rows and the first and third quarters of the
columns. Reflections and transposition give eight orientations. Extend each
line colour on an axis over its unit interval. Let $E$ be the total length on
both axes where the completion differs from the reference. The cuts are real,
so for $n\equiv2\pmod4$ each split column contributes $1/2$ whatever its
colour. A placement is \emph{local} if some completion and
orientation give $E\le n/100$.

Moving one cut by a cell can change linearly many agreements. Yet when $m=T$
the four cuts have little freedom locally. Each \emph{template} in our
catalogue specifies the axes and normalised pencil colours. Fill its agreements
and delete any surplus queen.

\begin{theorem}[Local bound and census]\label{thm:local}
Let $n\ge2$ be even. In any completion with $E\le n/100$ we have $m\le T$.
Equality forces $E\le7$ and four displaced steps on the axes, with at most one
interchange of adjacent lines. For $n\ge12$ precisely the templates with
$100E\le n$ give the local placements with $T$ queens of each colour.
Section~\ref{sec:injective} counts them at every even size. The count agrees
with Table~\ref{tab:counts} for $n\ge696$ and falls short by
exactly 16 at $n=694$.

For $n\ge70\,000$ the same conclusions hold if white additions and removals on
the axes each have total length at most $n/137$.
\end{theorem}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,text=pqInk,>=Stealth,
  rule/.style={draw=pqInk,line width=.45pt},
  head/.style={font=\footnotesize\bfseries,anchor=west,inner sep=0pt}]
  \node[head] at (0,5.55) {A\quad The rounding margin};
  \node[head] at (8.05,5.55) {B\quad Four switch windows, $n\equiv2\pmod {12}$};
  \begin{scope}[shift={(1.13,1.13)},x=9.4mm,y=.68mm]
    \foreach \y in {0,24,48}{
      \draw[pqInk!24,line width=.3pt] (-.52,\y)--(5.52,\y);
      \node[left] at (-.52,\y) {$\y$};
    }
    \foreach \i/\res/\base/\gap in {0/0/0/0,1/2/28/1,2/4/16/0,3/6/12/0,4/8/16/1,5/10/28/1}{
      \fill[pqBlue] (\i-.33,0) rectangle (\i+.33,\base);
      \fill[pqTeal!23] (\i-.33,\base) rectangle (\i+.33,\base+18);
      \draw[rule] (\i-.33,0) rectangle (\i+.33,\base+18);
      \draw[rule] (\i-.33,\base)--(\i+.33,\base);
      \node[font=\scriptsize,pqTeal!80!black] at (\i,\base+9) {$+18$};
      \ifnum\base>0
        \node at (\i,\base/2) {$\base$};
      \fi
      \node at (\i,-5.3) {$\res$};
      \node[pqAmber] at (\i,-11.6) {$\gap$};
    }
    \node[left] at (-.52,-5.3) {$r$};
    \node[left,pqAmber] at (-.52,-11.6) {gap};
    \draw[rule] (-.52,0)--(5.52,0);
    \draw[pqAmber,dashed,line width=.6pt] (-.52,48)--(5.52,48);
  \end{scope}
  \node at (3.49,4.92) {$28+18=46<48$};
  \draw[pqInk!30] (7.46,.08)--(7.46,5.67);
  \begin{scope}[shift={(11.08,3.96)},x=6.2mm,y=9.2mm]
    \foreach \y/\bits/\lab in {0/52/H,1/56/A,2/7/B,3/56/C}{
      \node[left] at (-3.28,-\y) {$\lab$};
      \foreach \i in {0,...,5}{
        \pgfmathtruncatemacro{\bitval}{mod(floor(\bits/pow(2,5-\i)),2)}
        \ifnum\bitval=1
          \fill[pqBlue] (\i-3,-\y-.3) rectangle ++(1,.6);
          \node[font=\scriptsize] at (\i-2.5,-\y) {W};
        \else
          \fill[pqInk] (\i-3,-\y-.3) rectangle ++(1,.6);
          \node[font=\scriptsize,text=white] at (\i-2.5,-\y) {B};
        \fi
      }
      \draw[rule] (-3,-\y-.3) rectangle (3,-\y+.3);
      \foreach \i in {-2,...,2}
        \draw[white,line width=.35pt] (\i,-\y-.3)--(\i,-\y+.3);
      \draw[pqTeal,line width=.9pt] (0,-\y-.4)--(0,-\y+.4);
    }
    \draw[pqAmber,line width=.95pt] (-1,-.32) rectangle (1,.32);
    \draw[pqAmber,line width=.7pt,<->] (-.5,.42) to[bend left=55] (.5,.42);
    \node[pqAmber,above] at (0,.67) {interchange};
    \node[right] at (3.26,0) {$n/2$};
    \node[right] at (3.26,-1) {$n/4+1/2$};
    \node[right] at (3.26,-2) {$n/2+1$};
    \node[right] at (3.26,-3) {$3n/4+1/2$};
  \end{scope}
  \node at (11.55,.31) {One row cut and three column cuts};
\end{tikzpicture}
\caption{Rounding and a winner missed by packed steps. In A the heights are in
units of $1/48$. The lower part is the fractional remainder at $r=n\bmod12$,
the upper part the local allowance. Even the largest total is $28/48+3/8=46/48<1$. The bottom row gives the eventual aggressor gap. In B the six labels at each cut run in increasing index order.
The middle pair at $H$ has exchanged places.}
\label{fig:rounding}
\end{figure}

For example, let $n=12k+2$ in the range of Table~\ref{tab:counts}. Number rows
$i$ and columns $j$ from zero. Figure~\ref{fig:rounding}B shows the row cut $H$
and column cuts $A,B,C$. After the interchange the white rows satisfy $i<6k$ or
$i=6k+1$ and the white columns $j<3k+1$ or $6k+2\le j<9k+2$. The white
diagonals satisfy
\[
 i+j+1<n,\qquad i-j<-4k-1\quad\text{or}\quad 0\le i-j<4k+1.
\]
There are $T$ agreements of each colour. This is entry 83 (zero-based) for both
residues 2 and 14 modulo 24 in \texttt{code/catalogue/catalogue.txt}. Four of
the 28 axis pairs require an interchange, accounting for 32 labelled
placements. No other residue requires one.

\begin{theorem}[Two restrictions on possible exceptions]\label{thm:restrictions}
Let $n\ge2$ be even. If a completion has $a$ white rows and $c$ white columns,
put $j_0=|a-n/2|+|c-n/2|$. Either condition below implies $m\le T$, with
equality attainable on balanced axes ($a=c=n/2$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item One axis consists of two consecutive halves of opposite colours.
The other is arbitrary.
\item $n\ge6\,228\,000+522\,000j_0$. In this case $m=T$ also forces
$E\le n/100$ in some orientation.
\end{enumerate}
\end{theorem}

Both tests leave the diagonals free. For (i) it suffices that the vacant lines
admit the stated colouring. To minimise $j_0$ in (ii), count the occupied lines
of each colour on each axis. Sum over the axes the excess, if positive, of the
larger count over $n/2$.

\paragraph{Relation to earlier work.}
Bosch~\cite{Bosch1999} gave an integer programming formulation. Jubin
rediscovered the construction~\cite{OEIS_A250000,Sloane2018}, and Yao and
Zeilberger~\cite{YaoZeilberger2022} studied pentagonal regions. Clinch,
Drescher, Huynh and Saffidine~\cite{CDHS2025} gave bounds and algorithms for
ordinary and toroidal boards. The limiting density on ordinary boards was
determined in~\cite{Density} and independently by Nazarov~\cite{Nazarov2026}.
The value $a(49)=349<350$~\cite{Davies2026Shortfall} shows that rounding down
cannot work at all sizes.

\paragraph{Structure of the proof.}
Section~\ref{sec:counts} gives the constructions and a minimum cut formulation.
The local argument in Sections~\ref{sec:local}--\ref{sec:catalogue} bounds a
weighted agreement count. The sampling cost of at most $3/8$ allows us to round
down (Figure~\ref{fig:rounding}A). The remaining slack restricts the axes and
then the diagonals, leaving a finite search.

Section~\ref{sec:global} applies stability from~\cite{Density} (Paper~I) twice.
The first comparison with a nearby multiple of twelve locates the axes. The
second bounds the border contribution and gives local entry, proving
Theorem~\ref{thm:main}. We then estimate the area of disagreement.
Section~\ref{sec:global} states all inputs from Paper~I, whose certificates are
in~\cite{DensityCode}.

Section~\ref{sec:half} proves the half-row bound by sampling and settles the
smallest local cases. Section~\ref{sec:orient} bounds agreements on balanced
axes (also used in Section~\ref{sec:global}) and selects an orientation.
Sections~\ref{sec:transport}--\ref{sec:border} control the diagonal errors that
survive border cancellation.

\section{Agreement counts and sharp lower bounds}\label{sec:counts}
Throughout, $n\ge2$ is even. Row $i$ and column $j$ have centres $y=i+1/2$ and
$x=j+1/2$. Their two diagonals have integer arguments $s=x+y=i+j+1$ and
$\rho=y-x=i-j$. A cell whose axes agree is a \emph{candidate} of that colour.
Fix the axes and assign prices $p\in[0,1]$ to white and $q=1-p$ to black. Write
$W_+,W_-$ for the white and black agreement counts. For the pencil pair $P$ put
\[
 H_p(P)=pW_++qW_-,\qquad V(p)=\max_P H_p(P),\qquad
 U=\min_{0\le p\le1} V(p).
\]
Since $W_+,W_-\ge m$ in any consistent completion, $m\le U$. Thus the price may
depend on the axes but must be common to all cells. We write $\ind$ for an
indicator and $z_+=\max(z,0)$. File paths for the computations are relative to
\texttt{code/}.

\subsection{The lower bound and two further completions}
Set $h_0=n/2$, $a=\fl{n/4}$ and $t=\fl{n/3}$. For integer cutoffs $B,C,S,L,e,F$
use the white tests
\begin{equation}\label{eq:basic}
 i<h_0,\qquad j<a\ \text{or}\ B\le j<C,\qquad
 i+j<S,\qquad i-j<L\ \text{or}\ e\le i-j<F.
\end{equation}
For $(B,C,S,L,e,F)=(h_0,n-a,n,-t,0,t)$ both axes are balanced and the smaller
count is $T$, proving $a(n)\ge T$. For Section~\ref{sec:half}
we also need the total
\[
 R(n)=\fl{(7n^2+12)/24}=2T+\ind_{12\nmid n},
\]
where the identity follows by residues modulo twelve. Keep the half rows. We
give balanced columns admitting two pencil pairs of total $R(n)$, one with
$W_+\ge W_-$ and one with $W_+\le W_-$. Thus at every price some pair scores at
least $R(n)/2$, giving $U\ge R(n)/2$ on these axes.

For $12\mid n$ use the basic choice twice. In residues $2,4,8,10$ increase $F$
to $t+1$, then obtain the second choice by a half turn with colour exchange,
preserving the axes. In residue 6 take
\[
 (B,C,S,L,e,F)=(h_0-1,n-1-a,n-1,1-t,e,t+1),\qquad e=0,1.
\]

\paragraph{Counting by quadrants.}
A half turn and colour exchange replace $(a,B,C,h_0,S,L,e,F)$ by
\[
 (n-C,n-B,n-a,n-h_0,2n-1-S,1-F,1-e,1-L),
\]
so it suffices to count white agreements. Apply inclusion--exclusion at the
corners $(X,Y)$ of each white rectangle. Take the three strict difference
cutoffs $g=L,e,F$ with signs $+,-,+$. Put $u=j-X$, $v=i-Y$. The quadrant counts
integers $u,v\ge0$ with
\[
 u+v\le l=S-1-X-Y,\qquad v-u\le b=g-1+X-Y.
\]
For $v\le b$ the length is $(l+1-v)_+$, and for $v>b$ it is $(l+b+1-2v)_+$. Sum
the two arithmetic progressions.

\paragraph{Checking a progression.}
Here and in Sections~\ref{sec:catalogue}--\ref{sec:global} write $n=12k+r$,
$k=k_0+u$ for integers $u\ge0$. Represent a quadratic by
\[
  (a,b,c)\qquad\longleftrightarrow\qquad a+bu+c\binom u2 .
\]
In \texttt{catalogue/progression.py} two nonconstant factors must both be
affine, with $u^2=u+2\binom u2$. Floor division and remainder modulo $d>0$
require $d\mid b,c$. To order endpoints, their difference must be constant or
affine with initial value and slope of the same strict sign. Thus each minimum
and maximum holds on the whole progression.

For $r=2,4,\ldots,12$ and $k_0=3$, \texttt{catalogue/attain.py} sums 864 signed
quadrant pieces over the three choices and both colours. It checks the
identities and signs above and counts directly for $k=0,1,2$.

\subsection{A cut on the pencils}\label{sec:cut}
Let $S,D$ be the sum and difference bits at a cell (one for white, zero for
black), with rewards $u,v\ge0$ for white and black agreement. The identity
\begin{equation}\label{eq:cut}
 uSD+v(1-S)(1-D)=v+uS-vD-(u+v)S(1-D)
\end{equation}
gives a directed edge $S\to D$ of capacity $u+v$ when the source side has bit
one. Encode a term $aS$ for $a\ge0$ by a constant $a$ less the cost of a source
edge of capacity $a$. For $a<0$ use an edge to the sink of capacity $-a$. A
minimum cut therefore maximises the score, even with arbitrary linear terms. A
feasible flow of equal value certifies the cut. We may also fix several bits
and maximise over their assignments.

The same identity gives supermodularity. If $P,P'$ are pairs of pencil words
and $\vee,\wedge$ act bitwise, then
\begin{equation}\label{eq:super}
 H_p(P)+H_p(P')\le H_p(P\vee P')+H_p(P\wedge P').
\end{equation}
Section~\ref{sec:clip} uses this inequality to restrict the pencil bits.

\section{The one per cent neighbourhood}\label{sec:local}

Weight each point of axis disagreement by its distance to the nearest switch on
that axis. Write $D$ for the resulting first moment. Thus a step displaced by
$a$ contributes $|a|$ to $E$ and $a^2/2$ to $D$, even at a half-integral cut.
Let $d_+$ and $d_-$ measure white additions and removals across both axes, so
$E=d_++d_-$. Since split columns occur in pairs, $E$ is integral.

\begin{proposition}[Local price]\label{prop:price}
For even $n\ge2$ and $E\le n/100$ there is a price $p$ such that
\begin{equation}\label{eq:local}
 V(p)\le \gamma n^2+\frac38-
       \max\left\{\frac{E^2}{750},\frac{D}{512}\right\}.
\end{equation}
For $n\ge70\,000$ the same estimate holds under the alternative hypothesis
$d_+,d_-\le n/137$.
\end{proposition}

The second, \emph{directed} bound allows more disagreement than the
\emph{total} bound when additions nearly balance removals, as in
Section~\ref{sec:global}. For $n<100$, $E\le n/100$ gives $E=0$ by integrality.
Theorem~\ref{thm:half}, proved independently, gives $V(1/2)\le R(n)/2\le\gamma
n^2+1/4$. Assume henceforth $n\ge100$.

We separate displacement of a switch from disorder near it. First restore the
lines far from all switches. Pack each remaining window into a step of the same
mass. Testing just one diagonal per candidate bounds the packed score and
measures the loss on undoing the packing. Six slope changes
account for the $3/8$.

\subsection{Packing and the price}
Use closed windows around the row switch and the three column switches, in that
order, with radii
\[
 n/28,\quad w,\quad n/8,\quad w,\qquad
 w=\begin{cases}n/16-1& n<3400,\\ 23n/372&n\ge3400.\end{cases}
\]
For the directed bound use radii $n/24,n/15,2n/15,n/15$ instead. Keep only
whole unit intervals in each window. Write $E_0$ for the disagreement inside
and $E_f=E-E_0$ for the rest. Each far error is a whole line. Restore all far
lines to the reference to obtain the \emph{near axes}. In each window pack the
white lines against the original white side, preserving their number. The
integer endpoints are
\[
 (H,A,B,C)=(n/2,n/4,n/2,3n/4)+z,\qquad z=(h,a,b,c).
\]
Thus white rows end at $H$ and white columns occupy $[0,A)\cup[B,C)$. Put
\begin{equation}\label{eq:tilt}
 m_0=h-b,\qquad J=h+a-b+c,\qquad Z=n+2a-2c,\qquad
 p=\frac12-\frac JZ,\quad \alpha=2p-1 .
\end{equation}
Here $m_0,J$ are integers, $\|z\|_1\le E_0$ and $|Z-n|\le2E_0$. For the total
bound $E_0\le E\le e=\fl{n/100}$. For the directed bound $E_0\le2n/137$ and
$|J|\le n/137$ since $J$ is the net near addition. Thus $|\alpha|\le1/49$ and
$p,q\ge24/49$ in either case. This fixed price cancels the leading effect of
moving the pencil cuts.

\subsection{Restoring the far lines}\label{sec:clip}
\begin{lemma}\label{lem:clip}
For any pencil pair we can restore the far lines and change the pencils with a
net gain of at least $nE_f/1024$ in $H_p$. Outside the bands below, the new
white pencil bits follow the reference tests
\begin{equation}\label{eq:reference}
 s<n,\qquad \rho<-n/3\quad\text{or}\quad 0<\rho<n/3
\end{equation}
with band radii in cell units given by
\[
\begin{array}{c|ccc}
 &s=n&\rho=0&\rho=\pm n/3\\ \hline
 \text{total},\ 100\le n<3400&n/24+1&n/16+2&n/48+1\\
 \text{total},\ n\ge3400&4n/93&6n/93&2n/93\\
 \text{directed}&n/30&n/20&n/60
\end{array}
\]
\end{lemma}

\begin{proof}
To control axis gains we first confine the pencils between two pairs. In
doubled score $K_\alpha=2H_p$ a line's \emph{gain} is the change from black to
white. A cell with other labels $r,c',d$ contributes
\[
 (1+\alpha)rc'd-(1-\alpha)(1-r)(1-c')(1-d).
\]
Extend to fractional labels by multilinearity. This gain is increasing in each
label with Lipschitz constant $1+|\alpha|$, at most both $n/(n-2E_0)$ and
$50/49$. Use cell averages on the reference axes. Each pencil line has
candidate weight at most $n/4$ per colour, hence at most $n/2$ in total.
Indeed, at integer arguments the unit intervals match, and any interval of
length $n/2$ meets the periodic reference columns in $n/4$ of each colour.

During restoration let $d_\pm$ refer to the current axes, including fractional
changes. For the total bound $d_++d_-\le e$ and $\alpha_+\le2d_-/(n-2e)$ since
only near changes set the tilt. With the opposite pencil fixed, the increase in
a pencil gain over the untilted reference is at most
$(nd_++nd_-)/(n-2e)$, hence at most
\begin{equation}\label{eq:lambda}
 \lambda=\frac{ne}{n-2e}\le\frac n{98}.
\end{equation}
For an axis line let $g$ be the untilted gain on the reference and $v$ the sum
of the two eligible lengths there, counting only cells where the other three
labels agree. The actual gain is at most
\begin{equation}\label{eq:axisgain}
 g+\frac{n d_+ +2v d_-}{n-2e}
 \ \le\ g+\frac{e\max(n,2v)}{n-2e}.
\end{equation}
For a far white addition under restoration one may replace $e$ by $e-1$ in the
last numerator. The line itself affects neither its gain nor the tilt.

\paragraph{Clipping.}
Call $P^+$ an upper clip if whitening any $r$ of its black bits costs at least
$r\lambda$ on the untilted reference (subject to any fixed bits). Whiten them
successively, keeping the opposite pencil identical on both boards at each
step. By~\eqref{eq:lambda} and~\eqref{eq:super},
\[
 K_\alpha(P)-K_\alpha(P\wedge P^+)
 \le K_\alpha(P\vee P^+)-K_\alpha(P^+)\le0 .
\]
Any excess cost gives at least that much gain on clipping. A half turn and
colour exchange give the lower clip $P^-$, applied by taking $P\vee P^-$. This
symmetry sends $z$ to $(-h,-c,-b,-a)$, fixes $Z$ and negates $\alpha$.

\paragraph{Paying for the extreme sums.}
Force $s\ge7n/4$ black and $s\le n/4$ white throughout clipping. In the high
corner both coordinates lie in the last quarter. Charge each lost white
agreement to its row, a far white addition. Only added white columns
contribute, at most $n/100$ even in the directed case. Reserve $\pi(y)=n/90$
per row centre $y\ge3n/4$, enough since $50/4900<1/90$, and set $\pi=0$ on
earlier rows. Reflect for low sums. We recover these
payments when restoring rows.

For the total bound, test each reference-black far line at the upper pencils,
taking $\pi=0$ for columns. Require
\begin{equation}\label{eq:far}
 g+\frac{(e-1)\max(n,2v)}{n-2e}+\pi\le -n/512 .
\end{equation}
By monotonicity this suffices whenever the pencils lie below the upper pair.
Reflection tests the other colour. Once restored, the rows alone permit us to
force $\rho>15n/28$ black and $\rho<-15n/28$ white without loss. In the
directed bound use $13n/24$ in place of $15n/28$.

\paragraph{Direct cuts for $100\le n<512$.}
To exclude far errors at equality we also require the left side
of~\eqref{eq:far} to be strictly below $-2\delta$, where $\delta=\gamma
n^2+3/8-T$. Maximise $K_0$ on the reference axes with bonus $\lambda$ per white
pencil bit. Optimality supplies the cost of further whitening. Low sums have no
black candidates and turn white. The reflected lower pair maximises with the
opposite bonus. The pairs are ordered, since a crossing on $r$ bits would, on
taking join and meet, improve the sum of the two objectives
by at least $2r\lambda$.

The verifier \texttt{local/clips.cpp} separates the two parity classes of
pencil crossings in~\eqref{eq:cut}. Scaling by $2(n-2e)$ makes capacities
integral even for split columns and gives bit bonus $2ne$. A sum has no
incoming cell edge, so a negative linear term can force it black. The replay
checks the flow, the attaining cut and the bands after restricting the tails.
It tests~\eqref{eq:far} on rows from $n/2+\fl{n/28}$ and columns in
\[
 [\fl{5n/16}-1,n/2-\fl{n/8})\ \cup\ [\fl{13n/16}-1,n).
\]
Restore all passing lines and their reflections. On 26 of the 206 sides some
lines remain, none owing the extra row payment.

For each nonempty subset of size $t\le e$ of the failing lines and their
reflections, fix these edits on the reference axes. Choose a white addition to
restore, using symmetry if necessary. For the near additions $u$ and removals
$v'$ we have $u+v'\le d=e-t$ and $j=v'-u=-J$ integral. For
each $-d\le j\le d$ put
\[
 \beta=\begin{cases}2j/(n-2e)&j\ge0,\\2j/(n+2e)&j<0,\end{cases}
 \qquad \lambda'=\frac{n(d-j)}{2(n-2e)}.
\]
Since $\alpha\le\beta$ and $2u\le d-j$, the actual gains are bounded by the
pinned gains at tilt $\beta$ plus $\lambda'$. Maximise with this tilt and bit
bonus, using scale $2(n^2-4e^2)$. Only an upper clip is needed. The gain on the
chosen line plus $\lambda'$ is at most $-n/512$ and strictly below $-2\delta$.
The 326 pinned optimisations cover every subsequent subset. Reapply the
original clips at the end. The totals for these boards are checked by
\texttt{local/checks.py}.

\paragraph{The parity prefix bound for $n\ge400$.}
Even sums meet only odd differences and conversely. We bound an upper clip by
taking the white sums in each parity class to form a prefix.

Allow $0<\xi\le n/97$, raising the ceiling to $n/76$ from side 694 and $2n/135$
from side $70\,000$. On the reference axes maximise $K_0+\xi\,\#\{\text{white
pencil bits}\}$ with high sums black and white bits prescribed by
\[
 s\le n,\qquad \rho\le-n/3\quad\text{or}\quad
 0\le\rho\le n/3\quad\text{or}\quad \rho\ge3n/4.
\]
These constraints permit further whitening and ensure that the upper clip
dominates the reflected lower clip even with different bonuses. We claim that
some maximiser has white supports contained in
\begin{equation}\label{eq:prefix}
\begin{aligned}
 &s<n+4\xi+1,\\
 &\rho<-n/3+2\xi+2/3\quad\text{or}\quad
 -6\xi-2<\rho<n/3+2\xi+2/3\quad\text{or}\quad \rho>3n/4-\xi .
\end{aligned}
\end{equation}

Work in one parity class, with mesh two on each pencil. A sum $s=n+v$ with
$n/4\le v<3n/4$ has no white candidate. By $(y,x)=(s+\rho,s-\rho)/2$ it meets a
whole black candidate at each difference in the corresponding interval below.
\[
\begin{array}{c|ccc}
 40v/n &[10,19]&(19,29]&(29,30)\\\hline
 40\rho/n &(19,21)&(-11,-7)&(-10,-7)\\
 \#\text{ sums at most}&9n/80+1&n/8+1&n/80+1\\
 \#\text{ differences at least}&n/40-1&n/20-1&3n/80-1
\end{array}
\]
If $r$ of the $b$ indicated differences are white, whitening one sum gains at
most $\xi-(b-r)\le\xi r/b$ since $b\ge\xi$. For an upper bound, fix these sums
black and increase each indicated difference bonus by $\xi$ times the ratio of
the sum count to the difference count. The table bounds the ratios and the
total bonus $\beta$ on the negative intervals, including their overlap. On the
positive interval the total is at most $n/12$.
\[
\begin{array}{c|ccc|c}
 n\text{ at least}&\multicolumn{3}{c|}{\text{ratio bounds}}&\beta\\\hline
 400&21/4&3&1/2&n/19\\
 694&5&261/100&39/100&n/19\\
 70\,000&23/5&251/100&17/50&2n/35
\end{array}
\]
Use the last applicable row. In all cases $8\xi+15<2t_*$ for
$t_*=7n/40-2\beta\le7n/100$. We shall show that all differences with increased
bonuses stay black. The upper bound will then be attained.

At the remaining free sums, $0<v<n/4$, the white and black candidates have
differences $-z$ and $z$ respectively, where
\[
 \text{white: } v<z\le n/2-v,\qquad
 \text{black: } v<z\le n/2+v .
\]
An upper endpoint on the mesh has weight $1/2$ from a split column. As $v$
increases, the white range shrinks. The black range grows on differences that
can be black, since $0\le\rho\le n/3$ is fixed white. Thus for fixed
differences the gains are nonincreasing. We can therefore take a maximiser with
a white prefix. Choose the shortest such prefix. Write $n+v$ for its last white
sum, taking $v=-1$ or $0$ if there is no addition. Put $t=v+1$, so $0\le t\le
n/4+1/2$ and $z\equiv t\pmod2$.

\paragraph{Optimising the differences.}
With sums white up to $s<n+t$, the sum cut on any difference lies at an integer
endpoint in the free coordinate. Write $f_\pm(z)$ for the black length less the
white at $\rho=\pm z$. For free differences,
\begin{equation}\label{eq:losses}
\begin{aligned}
 f_-(z)&=\begin{cases}
 (z-t)_+/2 & z\le n/4,\\
 \max(n/4-z,(n-t-3z)/2) & n/4\le z\le n/3,
 \end{cases}\\
 f_+(z)&=\begin{cases}
 (3z-n-t)/2 & n/3\le z\le n/2,\\
 \min(3n/4-z,(n-z-t)/2)& n/2\le z\le3n/4 .
 \end{cases}
\end{aligned}
\end{equation}
Indeed on $-z$ the black length is $\min(n/4,n/2-z)$ and the white length is
$(n/4-z)_++\min(n/4,z,(z+t)/2)$. On $z$ these lengths are
$\min(n/2,n-z)-\max(n/4,(n+t-z)/2)$ and $(n/2-z)_+$. Choose white precisely
when the loss is less than the bonus.

We first show $t<0.18n$. Otherwise the last addition sees white weight at most
$n/4-t+2$ but black weight at least $n/10-1$. Indeed $f_+(z)$ exceeds the bonus
on $9n/20<z<13n/20$, even on the subinterval with bonus $n/12$. Even with bonus
$\xi$ the last sum loses.

Suppose $t_*\le t<0.18n$ and put
\[
 r=(n-t-2\xi)/3,\qquad p'=(n+t+2\xi)/3 .
\]
With differences fixed, let $W$ and $B'$ be the white gain and black loss on
adding the last sum, before its bonus. Then
\begin{align*}
 W&\le \xi+1+(n/2-v-r)/2+1/2+q',\\
 B'&\ge (n/2+v-p')/2-1/2,\qquad
 q'=2+2(t-t_*)/3 .
\end{align*}
At the ordinary bonus, white needs $z\le t+2\xi$ or $z\ge r>n/4$. For extra
white choices with $7n/40<z<11n/40$, split at $n/4$. Below it we need
$z<t+2\beta$ and above it $3z>n-t-2\beta$. The two extra lengths are at most
$t-t_*$ and a third as much, giving the allowance $q'$ on the mesh. Every
$p'<z\le n/2+v$ is black, including the interval with increased bonus. The
half-unit errors allow for half weight at an upper endpoint. Thus
\[
 W+\xi-B'\le(8\xi-2t+9)/3+q'=(8\xi+15-2t_*)/3<0.
\]
This proves $t<t_*$. The same tests now show that all intervals of increased
bonus stay black.

\paragraph{The last sum.}
For $v>0$ sharpen the estimate by reoptimising the differences as we pass from
$t-2$ to $t$. Retain the formulas for $r,p'$. For $z\le n/4$ the gain at $-z$,
starting at $z=t+2j$, $j\ge0$, is $(\xi-j)_+-(\xi-j-1)_+$ by~\eqref{eq:losses}.
This telescopes to $\xi$ since $t+2\xi<n/4$. Smaller $z$ give zero.

Write $R(b)=\min\{1,(3b/2)_+\}$. The remaining white gains at $-z$ and the
black losses at $z$ are respectively
\[
 R(z-r)\quad(z\le n/2-v),\qquad
 R(z-p'+2/3)\quad(z\le n/2+v),
\]
again with half weight at an upper endpoint. To see this, near $r$ the new
white surplus is $\xi-f_-(z)=3(z-r)/2$, one more than before. Near $p'$ the old
black surplus was $3(z-p')/2+1$, one more than now. Taking differences of
positive parts gives the two ramps. Away from the transitions the relevant
differences stay fixed and the ramps give zero or one, including on the
prescribed bits.

For either ramp $R(z-c)$ ending at $b=n/2\mp v$, let $\theta\in[0,2)$ be the
distance from $c$ to the first mesh point at or above it. Beyond that term all
summands are one up to the endpoint rule. The sum differs from $(b-c)/2$ by
$R(\theta)-(1+\theta)/2\in[-1/2,1/6]$. Thus the net gain including the sum
bonus is at most
\[
 2\xi+\frac{n/2-v-r}{2}+\frac16
      -\frac{n/2+v-p'}2+\frac16=\frac{8\xi-2v+2}{3}.
\]
Minimality of the prefix makes the gain positive. Hence $v<4\xi+1$ and
$t+2\xi<6\xi+2$, also true for an empty addition. Applying \eqref{eq:losses}
gives~\eqref{eq:prefix}.

\paragraph{Axis margins.}
For the total bound take $\xi=\lambda$ below 3400 and $\xi=n/97$ thereafter.
After restricting the difference tails, \eqref{eq:prefix} and its reflection
give the bands in Lemma~\ref{lem:clip}. To test~\eqref{eq:far} enlarge the
white sets to these upper bounds.

For $512\le n<3400$ take the largest integer $v<4\xi+1$, set $t=v+1$ and use
$s\le n+v$ with difference bounds $-r,-t-2\xi,p',3n/4-\xi$. Round each cut to
the separating half-integer, making the test exact on unit cells at a fixed
line centre. On the same index ranges as for smaller boards,
\texttt{local/coarse.py} intersects intervals for the three other labels.
Eligible lengths are piecewise affine, so test both affine bounds at endpoints
and crossings of interval bounds. Over $36\,053$ knots on $1444$ sides the
least margin, including row payments, is $1089n/178784>n/512$. The doubled gain
per far line exceeds two throughout.

For $n\ge3400$ divide coordinates by $n$. Use sum cut $1+4/93$ and difference
cuts $-1/3+2/93,-6/93,1/3+2/93,3/4-1/93$. With error $\max(1/98,v/(49n))$
in~\eqref{eq:axisgain}, where $v$ again denotes total eligible length, and the
row payments above, the least margin is $25/4557$. This takes 23 knots on the
two row intervals starting at $15/28$ and split at $3/4$, and the column
intervals $[1/4+23/372,3/8],[3/4+23/372,1]$. A tested centre can miss its range
by at most half a cell. Sampling the other coordinate at centres costs at most
another half cell per pencil jump. Each of five jumps therefore costs at most
$50/49$ in doubled score. Since $25n/4557-5(50/49)>n/512$, the
required gain remains.

\paragraph{Directed bounds by interpolation.}
For the directed bound we need only the average cost as we restore the far
lines. Scale all far edits by $\theta\in[0,1]$, with $\theta=0$ giving the near
axes. Let $A_+,A_-$ be the near additions and removals and $F_+,F_-$ the far
ones. Put $b_0=n/137$, so $A_\pm+F_\pm\le b_0$.

In the white direction the numerator in~\eqref{eq:axisgain} is now bounded by
\[
 n(A_++\theta F_+)+2v(A_--A_+)_+
 \le \max(n,2v)(b_0+\theta F_+)
\]
with denominator $n-2E_0$. On a pencil take $2v\le n$. Since
$E_0\le2b_0-F_+$, we have
\[
 \frac{b_0+\theta F_+}{n-2E_0}
 \le\max\left\{\frac1{133},\frac{1+\theta}{135}\right\}
 =:\omega(\theta)
\]
by testing $F_+=0,b_0$. The same bound holds for black. Thus we may clip with
$\xi=n\omega(\theta)\le 2n/135$ at every parameter. At $\theta=0$ this gives
the directed bands of the lemma.

With the extreme sums fixed let $V_0(\theta)$ be the maximum doubled score. It
is a maximum of finitely many quadratics, hence continuous and piecewise
differentiable. At a differentiability point the quadratic of any clipped
maximiser is tangent to $V_0$. Thus $V_0'(\theta)$ is the sum of the far-line
gains with those pencils fixed, reversing signs for removals.

Bound the average gain per line, including row payments, on the four ranges
above with starting row $13/24$ and column radii $1/15,2/15,1/15$. Divide
$[0,1]$ into 24 equal parts. At each right endpoint replace $1/93$ in the cuts
by $\omega(\theta)+1/70\,000$ to cover the constants in~\eqref{eq:prefix}.
Allow error $\omega(\theta)\max(1,2v/n)$. Monotonicity extends each bound to
the whole part, since enlarging the white sets increases $g$ by at least the
absolute change in $v$. The interval test at 547 knots gives a mean upper bound
below $-n/420$ on each range. Even after sampling costs $5(50/49)$ the loss is
at least $n/512$ since $n\ge70\,000$. Integrate from zero to one.
\end{proof}

\subsection{A relaxation with one test per cell}\label{sec:routing}
On the near axes, retain just one pencil test per candidate. Every agreement
passes either test, so this \emph{routed score} bounds $H_p$ from above and
lets us optimise each pencil bit separately. Choose thresholds
\begin{align*}
 v&=(-h+2a+b+2c)/6,& K&=n+v,& t&=2n/3+v,& u&=n/3+v,\\
 L_0&=-n/3-v,& R_0&=n/3-v,& U_1&=u+\eta,& q\eta&=4J(a-c)/(3Z).
\end{align*}
Route white candidates with $x>t$ and black candidates with $x<U_1$ to the sum,
all others to the difference. Split a column straddling a threshold in
proportion to the two lengths. For comparison put
\[
 R_-=\frac{J}{Z}\left(h+b+\frac23(a-c)\right),\qquad
 R_+=\frac{J}{Z}\left(-h-b+2(a-c)\right),\qquad
 L=L_0+\frac{R_-}q,\quad R=R_0+\frac{R_+}p.
\]
Take white on sums $s<K$ and differences $\rho<L$ or $m_0<\rho<R$, splitting
the weight equally between colours at $\rho=m_0$ for this comparison. The
\emph{load} of a pencil line is $p$ times its routed white length less $q$
times its routed black length. This is exactly the gain from whitening the bit.
Indeed at integer arguments the column interval $(j,j+1)$ corresponds to the
row interval $(s-j-1,s-j)$ on a sum and to $(j+\rho,j+\rho+1)$ on a difference.

\paragraph{Ranges used in the calculation.}
In the total and directed cases respectively, $(|v|,|\eta|)$ is bounded
componentwise by $(n/300,n/3600)$ and $(n/240,n/3300)$. In both,
$|R_\pm|\le2E_0^2/Z$. The endpoint comparisons in \texttt{local/forms.py} and
\texttt{local/windows.py} are affine after scaling by $n$. For the total bound
test $z/n=\pm e_i/100$ at the eight vertices, where the $e_i$ are coordinate
vectors. For the directed bound $(h,a,-b,c)/n$ lies in the difference of two
simplices with vertices $0,e_i/137$. Test all 21 distinct vertex differences.
For $1/n$ test both endpoints of $[0,1/100]$, $[0,1/3400]$, $[0,1/70\,000]$ in
the respective rows of Lemma~\ref{lem:clip}. Vary the shifts of $u,L_0,R_0$
independently, allowing another half cell for rounding pencil cuts. The windows
round inwards. For instance, even at the largest positive outer difference the
black test stops before the $C$ window, of radius $n/16-1$, $23n/372$
or $n/15$ respectively.

\paragraph{The packed integral.}
Let $Q=z^{\mathsf T}Nz$ with
\[
 N=\begin{pmatrix}
 9&4&1&4\\4&20&-12&8\\1&-12&13&-12\\4&8&-12&20
 \end{pmatrix}.
\]
For the packed axes the continuous integral of the routed comparison is
\begin{equation}\label{eq:packed}
 \gamma n^2-\frac Q{24}
 +\frac{J(a-c)}Z\left(a+c-\frac23(b+h)\right)
 -\frac{Jm_0|m_0|}{2Z}
 +q\eta^2+\frac{R_-^2}{2q}+\frac{R_+^2}{2p}.
\end{equation}
To see this, start with $\eta=0$ and cuts $L_0,R_0$. On the three white column
intervals $[0,A),[B,t),[t,C)$ the eligible lengths are
\[
 x+R_0-(x+m_0)_+-(x+R_0-H)_+,\qquad x+L_0,\qquad K-x.
\]
Reflect for black. Integration gives the first four terms of~\eqref{eq:packed},
including a correction at zero from $(x+m_0)_+$ for $m_0<0$ and its reflection
for $m_0>0$. Separating these corrections and clearing $Z$ leaves cubic
identities, checked by \texttt{local/forms.py} on four points per variable.
Moving the black division from $u$ to $U_1$ gives $q\eta^2$, since its two row
thresholds differ by $2|x-u|$. The outer loads are $q(L-\rho)$ and $p(R-\rho)$.
Shifting their cuts to the zeros adds the last two triangle areas. The sum load
is zero throughout its band by $p(C-t)=q(U_1-A)$.

\paragraph{The sampling allowance.}
For the sum and difference profiles we need the trapezoidal sum minus the
integral. Both profiles are piecewise affine with compact support. Integrating
a positive part shows that a slope jump $b$ at fraction $\theta$ of a unit
interval contributes $b\theta(1-\theta)/2$. Integer knots cost nothing if we
average the limits at discontinuities, as at $m_0$. Only six positive jumps can
occur off the integers.
\[
\begin{array}{c|ccc}
 &\text{sum endpoint}&\text{difference endpoint}&\text{outer cut}\\ \hline
 \text{jump }p & t&-t&R\\
 \text{jump }q & n+U_1&n-U_1&L
\end{array}
\]
Indeed each rectangle has a trapezoidal section, with positive jumps only at
its ends. The sum rectangles on $[t,C)$ and $[A,U_1)$ switch on their common
weighted plateau. The difference rectangles on $[B,t)$ and $[U_1,B)$ each have
one end at $m_0$. All other rectangle endpoints are integral. The two outer
cuts have the stated jumps by their loads. The entire sampling cost is
consequently at most $3(p+q)/8=3/8$.

\subsection{Undoing the packing}\label{sec:irregular}
In window $i\in\{H,A,B,C\}$ let $\delta_i$ be the change of white indicator on
returning from the packed to the near axes. Each sign occurs $\kappa_i$ times,
on opposite sides of the packed endpoint. Let $M_i$ sum the distances of the
changed centres from that endpoint, and put $M=\sum_iM_i$. Then $M_i$ is
integral and at least $\kappa_i^2$, the value for the closest cells. Also
$2\sum_i\kappa_i\le E_0+\|z\|_1$ by the triangle inequality.

\paragraph{At the comparison pencils.}
Expand the score in the four changes. The linear coefficient at a centre is $p$
times the white length less $q$ times the black length in this table, where
$\bar u=\ce u-1/2$ rounds a strict pencil cutoff $u$.
\[
\begin{array}{c|ll}
 &\text{White}&\text{Black}\\\hline
 H&A-y+\bar R+(y-H)_+&y-\bar L-C+(H-y)_+\\
 A&H-x-m_0&n-\bar K+x\\
 B&x+\bar L+(B-x)_+&n-x-\bar R+(x-B)_+\\
 C&\bar K-x&x+m_0-H
\end{array}
\]
For instance at $H$ the white lengths are $A-(y-\bar R)$ and $(y-m_0-B)_+$. The
tie at $m_0$ counts half an end cell. At a fixed centre each half-integral
pencil boundary cuts the opposite axis at an integer. The slopes in the table
and the zero sums of the $\delta_i$ give a loss of at least $\min(p,q)M$.

Only row--column products remain. On $H\times B$ the coefficient is $q+\alpha
D^*$, where $D^*$ is the comparison white difference bit. The constant part
sums to zero, leaving a cost at most $4|\alpha|\kappa_H\kappa_B\le2|\alpha|M$.
On $H\times A$ subtract the constant $p$ from $p\ind_{\rho<R}$. The remaining
products have $\rho\ge R$, $y>H$ and $x<A$. Treat the reflected products at
$H\times C$ in the same way.

\paragraph{Changing the pencil bits.}
The sum load stays zero. Its contributing columns in the two outer windows see
constant rows throughout the band and the changes have zero mass. On the middle
difference band the packed lengths are
\[
 A+\min(\rho,0)+(m_0-\rho)_+,\qquad
 n-C-\max(\rho,0)+(\rho-m_0)_+ .
\]
The changes at $H,B$ add a common nonnegative amount $e(\rho)$ with
\begin{equation}\label{eq:overlap}
 \sum_{\rho\text{ in middle band}} e(\rho)\le M_H+M_B.
\end{equation}
To prove this, extend the decreasing row step and increasing middle column
step, with their edits, to the real line. At fixed $\rho$ the white overlap
minus the black overlap is still $m_0-\rho$, since the integrand is the sum of
the white indicators minus one and the edits integrate to zero. Both overlaps
therefore exceed their packed positive parts by the same nonnegative amount.
Integrate the white excess on $[-2n,2n]$. The linear terms integrate
$\delta_H,\delta_B$ against $2n+y-B,2n+H-x$ respectively and the product
integrates to zero. This gives $M_H+M_B$. The excess vanishes elsewhere and is
affine between consecutive integers because the edited endpoints are integral.
The trapezoidal rule is exact, proving~\eqref{eq:overlap}.

Thus the extra load costs at most $|\alpha|M$. The packed load is
$\alpha(|\rho-m_0|-|\rho|)/2$ by $p(A+n-C)=n-C-m_0/2$. If $Jm_0\ge0$, only the
interval between $m_0/2$ and $m_0$ can improve, with half weight at $m_0$. The
arithmetic progression sums to $|\alpha|(m_0^2+\ind_{m_0\ {\rm
odd}})/8\le|\alpha|m_0^2/4$. The fourth term of~\eqref{eq:packed} absorbs this
cost. If $Jm_0<0$, each argument costs at most $|Jm_0|/Z$.

On the positive outer band the lengths are $H-\rho-e_+$ and $B-U_1$ with $0\le
e_+\le\kappa_A$. The entire row window is sampled, and only a deleted white
column can cost an agreement. Let $A_l$ be the left end of the $A$ window. Up
to $\rho=H-A_l$ the load remains positive. Indeed $R_0-\rho\ge n/80$ and
$\kappa_A\le n/100$ in the total bound. For the directed bound $R_0-\rho\ge
n/108$ and $\kappa_A\le n/137$. For the last estimate, if packing extends the
white step, count white lines beyond the packed endpoint as additions. If it
shortens the step, count removals instead. In both cases
$p(R_0-\rho-\kappa_A)>2E_0^2/Z$. A gain from moving the bit can arise only at
$H-A_l<\rho<R$. Every missing pair there uses an added white row with $y>H$ and
a deleted white column with $x<A$. These pairs are disjoint from the products
with $\rho\ge R$ already charged. Their joint cost is at most
$p\kappa_H\kappa_A$. On the negative band the lengths are $t-B$ and
$n-H+\rho-e_-$, with $0\le e_-\le\kappa_C$. Reflection gives
$q\kappa_H\kappa_C$.

\subsection{Collecting the losses}
Let $l$ be the number of integer arguments in the middle band. Define
\begin{align*}
 G={}&\frac Q{24}
 -\frac{J(a-c)}Z\left(a+c-\frac23(b+h)\right)
 -\frac{l+E_0/2}Z(-Jm_0)_+\\
 &\hspace{15mm}-q\eta^2-\frac{R_-^2}{2q}-\frac{R_+^2}{2p}.
\end{align*}
Since $|m_0|\le E_0$, the preceding argument bounds the maximum routed score on
the near axes over all allowed pencil choices by
\begin{equation}\label{eq:routed}
 \gamma n^2+\frac38-G-\big(\min(p,q)-3|\alpha|\big)M
          +p\kappa_H\kappa_A+q\kappa_H\kappa_C .
\end{equation}
We shall use the slack in this bound to restrict individual pencil bits.

\begin{proof}[Proof of Proposition~\ref{prop:price}]
Use common bounds $\epsilon=2/137$, $Z_0=1-2\epsilon$ and $p_0=24/49$. Thus
$E_0\le\epsilon n$, $Z\ge Z_0n$ and $|J|\le n/100$. Write $u'=h+b$, $v'=a-c$.
Completing the squares gives
\[
 q\eta^2+\frac{R_-^2}{2q}+\frac{R_+^2}{2p}
 \le C=\frac{(u')^2-4u'v'/3+4(v')^2}{10^4 Z_0^2p_0}.
\]
In the three rows of Lemma~\ref{lem:clip} the middle band has at most $n/8+5$,
$12n/93+1$ and $n/10+1$ integers respectively. In particular $l+E_0/2\le9n/50$,
using $E_0\le n/100$ in the first row. Since $|a+c-2(b+h)/3|\le E_0$, the loss
$G$ is at least the minimum of
\[
 Q/24-C-\frac J{Z_0}\big(\sigma\epsilon v'-t m_0\big),
 \qquad \sigma=\pm1,\quad t\in\{0,9/50\}.
\]
Let $(w_i)=(11,10,19,10)$. Subtract $Q/35$ and, separately, the diagonal form
$(50/750)\sum_i z_i^2/w_i$. In every case the leading principal minors are
positive, by \texttt{local/windows.py}. Hence
\[
 G\ge\max\left\{\frac Q{35},\frac{50}{750}\sum_i\frac{z_i^2}{w_i}\right\}
 \ge\frac{\|z\|_1^2}{750}.
\]
Cauchy's inequality and $p^2+q^2\le25/49$ bound the two outer products
in~\eqref{eq:routed} by $5M/14$. Since $\min(p,q)-3|\alpha|\ge3/7$,
Lemma~\ref{lem:clip} now gives
\begin{equation}\label{eq:net}
 V(p)\le\gamma n^2+3/8-G-M/14-nE_f/1024 .
\end{equation}
Let $e_i,D_i$ be the contributions of window $i$ to $E,D$. The edits have zero
mass and opposite signs across the step, so they add $M_i$ to its packed
moment. The errors on the two sides of the reference cut have masses $(e_i\pm
z_i)/2$. Packing each against the cut gives a lower bound on the moment. Thus
\[
 \frac{z_i^2}2+M_i=D_i\ge\frac{e_i^2+z_i^2}4,\qquad
 E_0^2\le50\sum_i\frac{e_i^2}{w_i}\le750G+20M .
\]
Here we used Cauchy's inequality with $\sum w_i=50$ and $w_i\ge10$. Now
$E^2-E_0^2\le 4nE_f/137$ and $D\le\|z\|_1^2/2+M+nE_f/2$. Together
with~\eqref{eq:net} this proves both bounds in~\eqref{eq:local}.
\end{proof}

\begin{proof}[Proof of the local upper bound and the interchange assertion]
The six remainders $7n^2\bmod48$ in increasing order of the even residues are
$0,28,16,12,16,28$. Thus
\begin{equation}\label{eq:delta}
 \delta=\gamma n^2+3/8-T\le23/24<1.
\end{equation}
Hence $m\le T$ by Proposition~\ref{prop:price}. If $m=T$, then
$E^2\le750\delta\le719<27^2$. Thus even in the directed case $E\le n/100$ since
$n\ge70\,000$ there. Below side 100 the axes already coincide with the
reference, so assume $n\ge100$. Restoring any far line would gain more than
$\delta$ in undoubled score, net of corner costs. This follows from the
strengthened cut test for $n<512$, the interval test for $512\le n<3400$ and
$n/1024>\delta$ thereafter. Thus $E_f=0$ and~\eqref{eq:net} gives $M\le13$.

We claim that no pair of edits reaches an outer band, so both outer costs
in~\eqref{eq:routed} vanish. If $n<300$, then $\sum\kappa_i\le E\le2$ and
$\kappa_H(\kappa_A+\kappa_C)\le1$. Even allowing both costs gives
$3M/7\le\delta+25/49$, hence $M\le3$. So $E+M\le5$ in this range. For $n\ge300$
use $E+M\le n/100+13$. In either case a pair of edits at $H,A$ or $H,C$ has
absolute difference at most $n/4+E+M$, below both $5n/16-1$ and $29n/93$. This
proves the claim.

The moment loss is therefore at least $3M/7$. If $M\ge2$, then
$Q/35\le23/24-6/7$, giving $Q<4$. For $n<300$ we also have $\|2z\|_1\le4$. The
only vectors $2z$ on the allowed lattice with these bounds are zero and
$\pm(0,1,2,1)$, by direct substitution (\texttt{catalogue/guards.py}). All have
$J=0$ and the moment loss alone is at least one. For $n\ge300$ we have
$Z\ge294$ and $J^2\le3Q/2$ by the inverse form. The combined loss is at least
\[
 \frac Q{35}+1-7|\alpha|
 \ \ge\ 1-\frac{|J|}{21}+\frac{2J^2}{105}
 \ \ge\ \frac{163}{168}>\frac{23}{24}.
\]
Thus $M\le1$. The only possible edit interchanges the two lines adjacent to a
single packed endpoint.
\end{proof}

\section{From four windows to 580 templates}\label{sec:catalogue}
Suppose $m\ge T$ and $E\le n/100$. To recover every placement we must preserve
its occupants when changing pencil labels. The preceding proof, in
particular~\eqref{eq:routed}, gives
\begin{equation}\label{eq:filter}
 V(p)\le T+\Delta,\qquad
 \Delta=\delta-Q/35-3M/7\ge0,\qquad M\in\{0,1\}.
\end{equation}
Below side 100 use $p=1/2$ and $Q=M=0$. We have $Q\le805/24$, so $J^2\le3Q/2$
gives $|J|\le7$. Each $z_i^2$ is at most $Q(N^{-1})_{ii}$. The diagonal
$(19/12,5/4,55/12,5/4)$ and the lattice $h,b\in\ZZ$, $a,c\in\tfrac12\ZZ$ give
\[
 |h|\le7,\qquad |a|,|c|\le6,\qquad |b|\le12 .
\]
For $M=1$ interchange the two lines with indices $-1,0$ relative to one packed
endpoint. All candidate axes agree with the reference beyond
distance 15 from the switches.

\subsection{Forcing all but a bounded set of lines}
Assume $n\ge694$. On sums $s\le3n/8$ or $s\ge13n/8$ and differences
$|\rho|>15n/28$ use the only possible row colour. This preserves every queen.
Now apply~\eqref{eq:prefix} with $\xi=n/76$. Any clipping would gain more than
one per bit on average in undoubled score, since $n/76-n/98>2$
by~\eqref{eq:lambda} and the size assumption. This
contradicts~\eqref{eq:filter}, so deviations are confined to bands of radii
\[
 n/18\quad\text{at }s=n,\qquad n/12\quad\text{at }\rho=0,\qquad
 n/36\quad\text{at }\rho=\pm n/3.
\]
All axis edits lie within $E+1\le n/48$ of a switch. With these smaller axis
windows, \texttt{local/windows.py} verifies the endpoint orders for the wider
pencil bands over $0\le1/n\le1/694$. Again $l+E/2\le9n/50$ since the middle
band contains $l\le n/6+1$ integers.

By~\eqref{eq:routed} and $H_p\ge T$, two losses together cost at most $\delta$.
A suboptimal routed bit loses its absolute load. A candidate passing only its
retained test wastes its routed weight. We may sum the former over distinct
lines and the latter over distinct cells.

\paragraph{Outer differences and sums.}
The bounds on $z$ give $|v|<8$ and $|U_1-u|,|L-L_0|,|R-R_0|\le1/3$. Indeed each
shift is at most $2|J|E/(Z\min(p,q))\le14/48$. The outer loads are exactly
$q(L-\rho)$ and $p(R-\rho)$ here. A wrong decision at least two units from the
actual zero costs at least $48/49>\delta$. Thus only
\begin{equation}\label{eq:outerfree}
 |\rho-L_0|<3\qquad\text{or}\qquad|\rho-R_0|<3
\end{equation}
need be retained at the outer cuts.

For a sum in its band with the wrong colour, test the two columns below. The
axis colours and routing follow from $|s-n|\le n/18$ and the threshold bounds.
In both rows $\rho=s-2j-1$.
\[
\begin{array}{c|c|c|c}
 \text{Sum}&j&\text{Routed to sum}&\text{Difference}\\ \hline
 s\ge K+7\ \text{white}&\ce t,\ce t+1&\text{white}&
 -n/2<\rho<-n/4,\quad\rho-L\ge1\\
 s\le K-7\ \text{black}&\fl{U_1}-1,\fl{U_1}-2&\text{black}&
 n/4<\rho<n/2,\quad R-\rho\ge1
\end{array}
\]
If the difference has the opposite colour, the cell wastes at least $24/49$. A
matching difference costs at least as much in load or is forbidden outside its
band. The differences are distinct, so either row costs at least
$48/49>\delta$. This leaves
\begin{equation}\label{eq:sumfree}
 |s-K|<7 .
\end{equation}

\paragraph{Middle differences.}
For $48\le\rho\le n/12$ take $i=n/2+10,n/2+11$. Both cells have black axes,
$n/3+12<j<n/2-20$, and route to the difference. Their sums $2i-\rho+1\le n-25$
are white, so a black difference wastes both. For $-n/12\le\rho\le-48$ take
$i=n/2-12,n/2-11$. Both cells have white axes, $n/2+20<j<2n/3-12$, and sums at
least $n+25$, forcing black by the same test. Thus the middle window reduces to
\begin{equation}\label{eq:midfree}
 |\rho|<48 .
\end{equation}
In total there are at most 14 free sums and 107 free differences.

\subsection{One search for each residue modulo twelve}
Fix $n=12k+r$, $0\le r<12$ even. Use the baseline
\[
 s\le\fl K,\qquad \rho<\ce{L_0}\quad\text{or}\quad 0\le\rho<\ce{R_0}.
\]
This respects the forced labels. Four masks encode toggles on even sums,
odd differences, odd sums and even differences, in that order. Read each
from the low bit upwards in increasing order of the free indices.
Increasing $k$ by one moves the quarter cuts by odd integers but every free
pencil index by an even integer, preserving crossing parities. The verifier
\texttt{catalogue/classify.py} represents excesses by
\[
 (g,w,b')\quad\longleftrightarrow\quad
 (W_+-T,W_--T)=(gk+w,-gk+b').
\]

\paragraph{Why the counts are affine.}
Count the baseline on each monochromatic axis rectangle by quadrants,
reflecting for black. Both counts are quadratic with leading coefficient 21,
since changing boundedly many lines of the side-$12k$ reference affects only
$O(k)$ cells. Subtract $T=21k^2+7rk/2+\fl{7r^2/48}$. To price a sum toggle,
intersect each column interval with the row interval $[c,d)$ pulled back to
$[s-d,s-c)$, and with the baseline difference tests. Here $\rho<v$ is
$j\ge\ce{(s-v)/2}$. At a fixed $\rho$ use $[c-\rho,d-\rho)$ and note that $s\le
s_0$ is $j<\ce{(s_0-\rho)/2}$. Updating a difference after a sum toggle changes
only the possible crossing
\[
 j=(s-1-\rho)/2,\qquad i=j+\rho .
\]

Use the progression arithmetic of Section~\ref{sec:counts} with $k_0=57$. Axis
endpoints have integral slopes and pencil indices have even slopes, so rounding
errors are constant, also at the quadrant endpoint involving $l+b=S+g-2-2Y$.
The verifier checks divisibility and endpoint order, including membership of
each crossing. Each crossing correction is constant. The baseline excesses have
opposite slopes. On each free line both eligible counts have the same slope, 1
for sums, 2 for outer differences and 3 for middle differences.

\paragraph{Forcing the slope to vanish.}
For the linear functional $F=3(w+b')-Jg$ the search below certifies
\begin{equation}\label{eq:slope}
 F+\max(w,b')+|J|\le53.
\end{equation}
If both colours reach $T$, then $w+b'\ge0$. For $g>0$ we have $b'\ge gk$, so
the left side is at least $(k-J)g+|J|\ge k$. For $g<0$ use $w\ge-gk$ instead.
Either contradicts $k\ge57$ since $g$ is integral. Thus both colours
reach $T$ exactly when
\begin{equation}\label{eq:win}
 g=0,\qquad w,b'\ge0.
\end{equation}

\paragraph{Exhaustion.}
Pair even sums with odd differences and conversely. In each class enumerate
subsets of at most seven sums in Gray order, updating difference triples at
crossings. With sums fixed, maximise $F$ by adding all positive difference
contributions to the sum contribution. Maximise over the sum choices. Repeat
for $F+w,F+b'$ and take the larger bound separately for each class and the
baseline. Adding $|J|$ gives~\eqref{eq:slope}.

By~\eqref{eq:win} we need $F\ge0$. If $F_0$ is the baseline value and $F_1$ the
other class maximum, revisit this class with threshold $-F_0-F_1$. For a
difference of value $v$, retaining its baseline bit costs $v_+$ of the slack
and toggling it costs $(-v)_+$. Branch on every affordable choice, including
both at a tie. The largest surviving class list has 52 records. Join lists by
opposite slopes, allowing for the baseline, then test~\eqref{eq:win}. Across
six residues $1\,751$ candidate axis pairs yield 290 rules, with excesses
$(0,0),(1,0)$ or $(0,1)$. The catalogue stores each rule twice with identical
offsets and masks, once for each parity of $k$. These are the 580 templates.
Either parity gives the counts in Table~\ref{tab:counts}.

\subsection{The shorter boards}\label{sec:short}
To evaluate a rule at $n=12k+r$, $k\ge1$, first decode the masks on the long
progression. Then evaluate the affine endpoints and toggle positions at $k$.
Reindexing masks after substitution would be ambiguous where windows overlap.
Retain just the rules with $100E\le n$. A displacement $z_i$ with interchange
indicator $m_i$ contributes to $E$ the amount
\[
 |z_i|+2m_i(1-|z_i|)_+ .
\]

For every even $12\le n<694$, \texttt{catalogue/literal.cpp} independently
enumerates lattice displacements with $\|z\|_1\le\fl{n/100}$, trying each
interchange and none. Apply the tests on $E$ and~\eqref{eq:filter}, leaving all
pencil bits free.

For a free bit let $a_+$ be the number of white axis candidates on its line for
which the other pencil can still be white, and $b_+$ the number for which it is
fixed white. Define $a_-,b_-$ similarly. If $pb_+-qa_->\Delta$, a black choice
is impossible. Whitening would take a score of at least $T$ above $V(p)$. If
$a_-=0$, one may choose white without losing any agreement. Apply these rules
and their colour reversals until none applies, updating the counts at every
crossing. In the first test the verifier uses weights $Z-2J,Z+2J$, multiplying
both sides by $1680Z$ to clear denominators.

Each parity leaves at most nine sums and 21 differences. Enumerate the sums and
maximise each difference independently. As before, use the other class maximum
to prune branches unable to reach $T$, keeping ties. Combine lists and require
$\min(W_+,W_-)\ge T$.

Finally reset sums outside $|s-n|\le4$ and the differences farther than four
from $\{0,\pm n/3\}$ to the reference. The verifier checks cell by cell that
this last step leaves the agreement sets unchanged. For all $12\,396$ records,
\texttt{catalogue/summary.py} matches the counts and normalised labels to the
translated rules with $100E\le n$.

\subsection{From templates to placements}\label{sec:injective}
For $n\ge12$ fill each qualifying template and delete any one queen of the
surplus colour, if present. Normalisation preserved every queen, so this gives
all local placements with $T$ of each colour.

For uniqueness we need an occupant after deletion on every axis line, both
central diagonals and every pencil line on which normalised templates can
differ. Below side 694 the direct search checks these counts, deducting one on
lines of the surplus colour.

For $n\ge694$ the catalogue offsets put all changes within four of a reference
switch. On each continuous reference axis line measure the eligible length for
its colour, ignoring the line's own test. At any axis or pencil switch test
both colours. The minimum is $n/12$ by 104 endpoint checks in
\texttt{catalogue/guards.py}. Indeed on an axis the other boundaries have
slopes $0,\pm1$ and intercepts in twelfths of $n$, so lengths are affine
between multiples of $n/24$. At those endpoints and the four pencil switches a
mesh of $n/96$ contains every crossing.

For an unchanged axis line use its centre. For a changed axis line or variable
pencil use the nearest switch with the required colour, including both central
diagonals. This moves the fixed argument by at most four. Round the free
coordinate to a cell centre, moving it by at most half a unit. At each
competing cut only the eligible side can lose points. Thus on an axis line we
lose at most five per cut of the other axis and nine per pencil cut, at most
$3\cdot5+4\cdot9=51$. On a pencil line take the column as free coordinate.
Allow five per column cut, nine for the row cut, and five at each board edge in
the row coordinate. The other pencil argument moves by at most five and has
speed two, so allow $(5+4)/2<5$ per cut there. This costs at most
$3\cdot5+9+2\cdot5+3\cdot5=49$. Each rounded centre receives length at most
one. Thus at least $n/12-51>1$ cells remain.

Thus the placement determines the axes and every variable pencil bit. Since
distinct reference axis pairs are at distance at least $n$, the orientation is
unique. White counts in the windows recover the packed endpoints and hence the
edits. We now know the template and any deleted cell. With $a_0$ balanced and
$b_0$ white-surplus templates per orientation, a half turn and colour exchange
pair the two kinds of surplus, giving the labelled count
\[
 8\big(a_0+2b_0(T+1)\big).
\]
Let $A_r(X),B_r(X)$ enumerate balanced and white-surplus rules respectively
with weight $X^E$. Sum coefficients through degree $\fl{n/100}$ to obtain
$a_0,b_0$. The last column gives the first side in each
residue admitting every rule.
\begin{center}
\small
\begin{tabular}{@{}rlll@{}}
\toprule
$r$ & $A_r(X)$ & $B_r(X)$ & First side\\\midrule
0 & $4$ & $0$ & 12\\
2 & $40X+28X^2+10X^3+2X^4$ & $4X^2+2X^3+2X^5$ & 506\\
4 & $16+4X+4X^2+4X^3+2X^4+2X^5$ & $0$ & 508\\
6 & $10X+6X^2+4X^3$ & $0$ & 306\\
8 & $16+6X+8X^2+4X^3$ & $X^5$ & 500\\
10 & $40X+32X^2+10X^3+4X^4+6X^5+2X^7$ & $2X^2+2X^3$ & 706\\
\bottomrule
\end{tabular}
\end{center}
Thus $E\le7$. Only two balanced rules in residue 10 require seven, with
displacements $\pm(-1,3/2,3,3/2)$. The last side missing any rule is 694, with
$8\cdot2=16$ placements missing and $4\,496\,032$ remaining. Exactly four rules
with an interchange occur in residue 2, two at $H$ and
two at $B$, all balanced.

Exactly $8a_0$ placements are \emph{saturated}, admitting no further queen.
Each other placement admits a unique extra queen. Indeed, normalise a
completion of any extension. Removing the extra queen recovers the unique
template and deleted cell. This proves the gap once all optima are local.

Divide the counts by eight up to board symmetries, which act freely on
orientations, or by sixteen if colours may also be exchanged. Only a half turn
with colour exchange could further stabilise the reference axes. It would
reverse colours on each central diagonal, impossible since both have occupants.

For $n=2,6,10$ the neighbourhood is empty. For $n=4,8$ the reference axes are
forced. Choose $T$ white candidates, then $T$ black candidates off their
diagonals. The direct count in \texttt{catalogue/templates.py} gives 9 and 52
placements in one orientation and 72 and 416 distinct placements respectively
under the eight symmetries. This completes the proof of
Theorem~\ref{thm:local}.

\section{Entry and stability of the occupied sets}\label{sec:global}
To apply the local theorem we must find an orientation with $E\le n/100$. We
compare with a concentric square of side divisible by twelve. A crude
comparison locates the axes well enough to bound diagonal errors. Counting the
border again with these bounds gives entry. We shall reuse the border counts in
Section~\ref{sec:border}.

\subsection{The two reference borders}\label{sec:geometry}
Write $N=12k$, $n=N\pm2d$, $1\le d\le k/2$. Index the comparison square from
zero, so in the plus case the original square starts at $-d$. In the next two
tables and Sections~\ref{sec:orient}--\ref{sec:border} put the quartered axis
first. Use the white tests
\begin{equation}\label{eq:quarter}
\begin{aligned}
 &i<3k\ \text{or}\ 6k\le i<9k &&\text{on rows},\\
 &j<6k &&\text{on columns},\\
 &i+j<N &&\text{on sums},\\
 &-4k\le i-j<0\ \text{or}\ i-j\ge4k &&\text{on differences}.
\end{aligned}
\end{equation}
After transposition $i+j=s-1$ and $i-j=-\rho$ in the notation of
Section~\ref{sec:counts}. Equation~\eqref{eq:quarter} fixes the tie
conventions. Extend its tests to the larger square.

\paragraph{Padding ($n=N-2d$).}
Count the added rows in full, then the remaining parts of the added columns.
Substitution gives the agreement intervals below, with enclosing ranges for
$i+j$ and $i-j$.
\[
\begin{array}{@{}llll@{}}
\toprule
 \text{Line}&\text{Other coordinate}&\text{Sums}&\text{Differences}\\
\midrule
 0\le i<d &[i+1,i+4k+1)&[0,6k)&[-4k,0)\\
 N-d\le i<N &[i-4k+1,i+1)&[18k,24k)&[0,4k)\\
 0\le j<d &[6k,9k)&[6k,10k)&[4k,9k)\\
 N-d\le j<N &[3k,6k)&[14k,18k)&[-9k,-4k)\\
\bottomrule
\end{array}
\]
This gives $7kd$ agreements of each colour.

\paragraph{Cropping ($n=N+2d$).}
For $1\le l\le d$ restrict the other coordinate to $[0,N)$. The last column
bounds $i-j$ on cells with matching reference axes that fail a
reference pencil test.
\[
\begin{array}{@{}llll@{}}
\toprule
 \text{Line}&\text{Other coordinate giving agreement}
                 &\text{Count}&\text{Extra differences}\\
\midrule
 i=-l &[0,4k+1-l)&4k+1-l&[-7k,-4k)\\
 i=N-1+l &[8k+l,N)&4k-l&[4k,7k)\\
 j=-l &[6k,9k)&3k&[1,4k)\\
 j=N-1+l &[3k,6k)&3k&(-4k,0)\\
\bottomrule
\end{array}
\]
Summing gives $14kd-d^2$ since $\sum_{l=1}^d(2l-1)=d^2$. The corners restore
$d^2$. For $1\le l,m'\le d$, agreement at $(-l,-m')$ requires $l>m'$ and at
$(N-1+l,N-1+m')$ requires $l\ge m'$, both sufficient. The other corners have
opposite axes. Thus either border contributes exactly $14kd$, the linear term
in $2\gamma n^2=42k^2\pm14kd+7d^2/6$. Outside the corners each colour
contributes at most $7kd$.

\subsection{Two applications of stability on a multiple of twelve}
Paper~I gives $a(12k)=b(12k)=21k^2$ for every positive
$k$~\cite[Theorem~1.1]{Density}. Its two further inputs apply to arbitrary
fixed axes on side $N$. Write $U$ for their value in counts
(Section~\ref{sec:counts}), $j'$ for their imbalance
(Theorem~\ref{thm:restrictions}) and $E_*$ for the least
disagreement over orientations.
\begin{enumerate}[leftmargin=1.7em,label=\textup{(\roman*)}]
\item We have $U\le21k^2+275/640$. If $U>21k^2-N^2/3\,000\,000$,
then each colour has at least $11k/2$ lines on each
axis~\cite[Proposition~4.1]{Density}. Use the global loss inequality with
$s=U/N^2$ for the first assertion. For the second, a smaller count would give
$r\ge8$ in the notation of Paper~I.
\item Take any $s\le\min(21k^2,U)$. With nonnegative roots put
\[
 k^2t_0^2=640(21k^2-s)+275,\qquad k^2t^2=k^2t_0^2-135 .
\]
Then by~\cite[Proposition~5.2]{Density},
\begin{equation}\label{eq:entry}
 t_0^2<1/100\,000\quad\Longrightarrow\quad
 (j'/k)^2\le8t^2,\qquad E_*\le83kt+32 .
\end{equation}
Here the parameters of Paper~I are $s/N^2$, $\tau=1/k$,
$M=8j'/k$ and $X=E_*/N$.
\end{enumerate}
Both estimates allow either parity of $k$. In (ii) a lower bound on the
weighted score at a minimising price suffices for $s$.

\begin{lemma}[Entry]\label{lem:entry}
In the ranges of Table~\ref{tab:counts} put $H=n/545\,000$. If $m\ge\gamma
n^2-H^2$, every completion has $E\le n/100$ in some orientation.
\end{lemma}
\begin{proof}
For $n=12k$ we have $k\ge6000$. If $H<1$, integrality gives $m\ge21k^2$. Take
$s=21k^2$ in~\eqref{eq:entry}. Then $t_0^2=275/k^2<1/100\,000$ and
$kt=\sqrt{140}$. The directed counts $d_+,d_-$ differ by at most $j'$. Thus
each is at most
\[
 (E_*+j')/2\le\big((83+\sqrt8)\sqrt{140}+32\big)/2<525\le n/137 .
\]
The directed bound and the residue-zero census give $E=0$. If $H\ge1$, take
$s=21k^2-H^2$. Then $k\ge45\,000H$, so $t_0^2\le915/45\,000^2$ and
$E_*\le83kt_0+32\le n/100$.

Otherwise write $n=N\pm2d$. The thresholds are equivalent to
\[
 \begin{array}{lll}
 + & d=1,2,3, & k\ge550\,000\,000d,\\
 - & d=1,2, & k\ge750\,000\,000d .
 \end{array}
\]
Keep the given labels on side $N$, extending arbitrarily as needed. Returning
to side $n$ fixes both middle switches and shifts each quarter switch by $d/2$.
Even allowing $4d$ extra lines for the plus sign, the total or either directed
count increases by at most $5d$.

\paragraph{First comparison.}
Even charging all $n^2-N^2$ removed cells for the plus sign, each colour
retains at least $21k^2-42dk-H^2$ queens. This exceeds $21k^2-N^2/3\,000\,000$
even with $H$ enlarged to $n/2000$, since $166(n/2000)\le k$. Hence (i)
applies. We claim
\[
 U\ge21k^2-cdk-H^2,\qquad c=8.28\ \text{for }+,\quad c=7\ \text{for }- .
\]
For padding use $U\ge m$. For cropping suppose $U<21k^2$ and take a minimising
price. If a colour has weight $w$ and retained line counts $a,c'$ on the axes,
assigning it both pencils gives $wac'\le U$. A removed row of this colour costs
at most $wc'\le21k^2/a\le42k/11$ across retained columns, and likewise for a
removed column. Thus the retained pencils give
\[
 U\ge m-4d(42k/11)-4d^2\ge21k^2-8.28dk-H^2.
\]
Apply~\eqref{eq:entry} with $s=21k^2-cdk-H^2$. Since $H\le k/45\,000$,
$t_0^2<1/100\,000$. In the resulting orientation $j'\le\sqrt8\,kt_0$ and
$d_\pm\le(E_*+j')/2\le\big((83+\sqrt8)kt_0+32\big)/2$. The table bounds $d_\pm$
by $\theta N$ and $j'$ by $\eta N$. The last column bounds the pencil changes
below, in units of $N$.
\[
\begin{array}{c|cccc}
 &t_0\text{ at most}&\theta&\eta&\beta\\\midrule
 +&0.003155&0.0113&0.00075&0.092\\
 -&0.00251&0.009&0.0006&0.04
\end{array}
\]

\paragraph{A budget for diagonal errors.}
On side $N$ count agreements without weights. Each colour starts with at least
$(\gamma-10^{-7}/2)N^2$ since $84dk+2H^2\le10^{-7}N^2$. Fix the extreme sums
$s\le N/4$, $s\ge7N/4$ as in Section~\ref{sec:clip}. Each lost agreement
requires additions of its colour on both axes. Their counts sum to at most
$\theta N$, so the cost per colour is at most $\theta^2N^2/4$.

Apply both prefix clips with bonus $\xi=2N/135$. At zero tilt the increase in a
pencil gain is at most the number of additions, and the reverse bound uses
removals. Thus each bit changed by the clips gains at least $\xi-\theta N$ on
average. Let $B_s,B_d$ count these changes on sums and differences, excluding
the extreme sums. Put $b=(B_s+B_d)/N$, $\epsilon=10^{-7}+\theta^2/2$. Write
$x\ge y$ for the resulting two agreement counts divided by $N^2$. Then
\[
 x+y\ge 2\gamma-\epsilon+(2/135-\theta)b,\qquad
 y\ge \gamma-\epsilon/2-(1/4+\theta)b .
\]
Indeed the reference bound of $N/4$ candidates per colour on a pencil line
increases by at most $\theta N$.

For an upper bound, balance each axis by recolouring its least occupied
majority lines, counting all agreements as occupied. The majority has at least
$N/2$ lines, averaging at most $2xN$ agreements. Choose both sets before
recolouring to charge every loss. Lemma~\ref{lem:orientation} bounds the
balanced total by $2\gamma N^2$, so $x+y\le2\gamma+2\eta x$.
Eliminating $x,y$ yields
\begin{equation}\label{eq:budget}
 b\le\frac{2\gamma\eta+(1-\eta)\epsilon}
 {(1-2\eta)(2/135-\theta)-2\eta(1/4+\theta)}
 \le\beta .
\end{equation}
Return to the original labels for the border count.

\paragraph{Second comparison.}
On either side of a reference switch, \eqref{eq:prefix} confines
clipped errors to widths
\[
\begin{array}{c|cccc}
 \text{switch}& s=N&\rho=0&\rho=\pm4k&|\rho|=9k\\\hline
 \text{width}&4\xi+1&6\xi+2&2\xi+2/3&\xi
\end{array}
\]
where the last width concerns only $|\rho|\le9k$. Allow an extra integer per
interval, the exceptions in~\eqref{eq:budget} and all extreme sums. Each
transverse line meets a strip at most $d$ times. The strips of a given colour
use disjoint diagonal ranges within each pencil (Section~\ref{sec:geometry}).

\emph{Cropping.} Start with the reference cost of at most $7dk$ per colour
outside the corners. On removed lines of the correct colour, added
agreements cost at most
\[
 d\big(\theta N+10\xi+B_d+10\big)
\]
per colour. Indeed, each addition requires an opposite axis change towards that
colour or an erroneous difference in the cropping table. For white the ranges
$[-7k,-4k)$ and $[1,4k)$ meet one side of each outer switch and one of the
middle switch, giving $(2+2+6)\xi$. Black is symmetric.

As in the first comparison, we may assume $U<21k^2$ when cropping. A removed
line of the wrong colour forfeits at least $3k$ reference agreements. Let $w$
be the weight of its new colour. Both retained counts of that colour are at
least $6k-j'\ge5.99k$, so $w\le3/5$ by $wac'\le U$. Against unchanged opposite
lines, a new agreement needs a sum error. The sums $s$ lie in $[3k-d,21k+d]$ on
the side of $N$ corresponding to the old colour. Indeed an opposite column lies
in one half and an opposite row in the second and fourth or first and third
quarters. At most $d+1$ of the sums can be extreme. The new weight on this line
is therefore at most
\[
 w(\theta N+4\xi+B_s+4d)\le (1-w)3k .
\]
Thus wrong lines cannot increase the estimate. Weighting the two bounds by
prices summing to one and allowing all $4d^2$ corners, the
excess over $7dk$ is at most
\[
 d(\theta N+10\xi+\beta N+100d)\le3.1dk .
\]

\emph{Padding.} Give the added lines the reference colours in the chosen
orientation. Retain all old pencil labels. Each colour has $7dk$ reference
agreements on the border. The sums on these agreements are far from $N$ by the
first table of Section~\ref{sec:geometry}. On the quartered axis charge all
extreme sums, at most $N/4$ choices per colour. This already covers the middle
difference band. Indeed there $\min(s,2N-s)\le2d+6\xi+2<N/4$ on those strips.
The other strips use differences of magnitude at least $4k$. The remaining
possible difference errors meet one side of each outer switch and one end at
distance $9k$, giving $5\xi$ in total. Thus at most
\[
 d(\theta N+N/4+5\xi+\beta N+100d)\le4.48dk
\]
agreements per colour are lost. In both estimates $100d$ inside the parentheses
more than covers the displayed rounding and corner costs.

Cropping thus costs at most $(7+3.1)dk$ in weight, while padding adds at least
$(7-4.48)dk$ per colour. With the new extension where needed,
$U\ge21k^2-c'dk-H^2$ for $c'=3.1,4.48$ respectively. A second application
of~\eqref{eq:entry} gives
\[
 t_0^2\le640(c'd/k+1/45\,000^2)+275/k^2,\qquad
 (83+23/8)t_0\le7/40 .
\]
In the resulting orientation each directed count on side $n$ is at most
$(7k/40+32)/2+5d\le n/137$. Proposition~\ref{prop:price} gives
$E^2\le750(H^2+3/8)$, hence $E\le n/100$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:counts} gives $a(n)\ge T$. In the stated ranges either $12\mid
n$ or $n/545\,000\ge1$, so Lemma~\ref{lem:entry} applies to every placement
with $m\ge T$. Theorem~\ref{thm:local} and Section~\ref{sec:injective} give the
value, count and gap. For smaller multiples of twelve Paper~I
gives the value and gap.
\end{proof}

\subsection{The occupied sets}\label{sec:area}
Fill each occupied unit cell with its queen's colour. Compare the three states
(white, black, vacant) with the continuous agreements of the reference axes
and~\eqref{eq:reference}. Each ideal colour covers area $\gamma n^2$. Let
$\mathcal D$ be the least area of disagreement over the eight orientations,
counting a change of colour once.

\begin{theorem}[Occupied sets]\label{thm:area}
In the ranges of Table~\ref{tab:counts}, the maximum of $\mathcal D$ among
optimal placements is as follows.
\[
\begin{array}{ccccccc}
 n\bmod12&0&2&4&6&8&10\\\midrule
 \max\mathcal D &
 \dfrac{7n}{6}&\dfrac{33n-14}{9}&\dfrac{33n-49}{9}&
 \dfrac{10n-13}{4}&\dfrac{33n-23}{9}&\dfrac{51n-94}{9}
\end{array}
\]
In each residue the same maximum holds locally for $T$ queens per colour from
the corresponding first side in Section~\ref{sec:injective}. At every even
$n\ge12$ such local placements have $\mathcal D\le17n/3$ and a
unique closest orientation.

For any placement in the ranges of Table~\ref{tab:counts} put $h_*=\sqrt{\gamma
n^2+3/8-m}$. Then
\[
 \mathcal D\le300\,000\,n h_*,
 \qquad
 \mathcal D\le300\,n h_*\quad\text{if }h_*\le n/545\,000 .
\]
The second estimate holds already for $n\ge696$, $E\le
n/100$ and $h_*\le n/4000$.
\end{theorem}

\begin{proof}
\emph{Exact disagreement.} For a filled template compare with the ideal in its
own orientation. Let $U_s,U_o$ be the common occupied areas of like and unlike
colours respectively. Counting the three states gives disagreement
\[
 W_++W_-+2\gamma n^2-2U_s-U_o .
\]
A surplus deletion increases this by at most one, with equality on deleting a
cell wholly inside the ideal region of its own colour. For $n\ge694$ take
$(i,j)=(\fl{n/4},\fl{n/8})$ for white, its half turn for black. These two cells
are far from every free cut.

To compute the overlaps by quadrants, divide each unit cell into $6\times6$
squares and draw both diagonals in each. All ideal cutoffs are multiples of
$1/6$, so each of the 144 equal triangles has constant interior labels. At
centroid offsets $(\alpha,\beta)$ from $(i,j)$ the ideal white tests are
\[
 \begin{array}{ll}
 i<n/2, & j+\beta<n/4\ \text{or}\ n/2\le j+\beta<3n/4,\\
 i+j+\alpha+\beta<n,& i-j+\alpha-\beta\in(-\infty,-n/3)\cup(0,n/3).
 \end{array}
\]
Intersect the four integer intervals or unions of intervals (their complements
for black) with the template tests. Count each product by inclusion--exclusion
and divide by 144 to obtain $U_s,U_o$.

The new cutoffs have integral slopes on the axes and even slopes on the
pencils. With $k_0=57$, \texttt{catalogue/summary.py} checks that each
template's quadratic term vanishes. After the unit allowance for a surplus, the
slope and value at 57 are bounded by the corresponding entries of the formula,
with simultaneous equality for two templates per progression.

For every even side from 12 through 742, \texttt{catalogue/literal.cpp} also
clips cells against the ideal pentagons. All intersections lie on the sixths
grid, so polygon areas are exact. The search finds an interior cell for each
surplus, and \texttt{catalogue/summary.py} matches all $13\,656$ filled areas
to the affine expressions at the actual $k$. Thus on shorter boards we simply
maximise over rules with $100E\le n$.

Write $d$ for the discrepancy in the template orientation. We have $d\le17n/3$
and $2d<7n^2/24$, the latter directly for $n<40$ and by the first bound
thereafter. To compare ideals, divide each unit cell on side twelve by both
diagonals. Of the 576 equal triangles, the seven other orientations disagree
with the reference on $168,180,180,336,336,336,336$ respectively
(\texttt{catalogue/summary.py}). Thus distinct ideals differ on area at least
$7n^2/24$. The triangle inequality gives uniqueness.

\emph{Near equality.} For $h_*\le n/545\,000$ in the ranges of
Table~\ref{tab:counts}, Lemma~\ref{lem:entry} gives a local orientation. More
generally assume $n\ge696$, $E\le n/100$ and $h_*\le n/4000$.
By~\eqref{eq:local}, \eqref{eq:net} and $J^2\le3Q/2$,
\[
 E\le28h_*,\qquad |J|\le(29/4)h_* .
\]
For the original additions and removals define
\[
 \lambda_\pm=\frac{n}{n-2E}d_\pm+\frac n2(\pm\alpha)_+,
 \qquad \lambda_++\lambda_-\le\frac{n(E+|J|)}{n-2E}\le36h_* .
\]
Only white additions and positive tilt can increase a white pencil gain, and
conversely for black. Thus $\lambda_\pm$ bound the two increases. Each is at
most $n/98$ as in~\eqref{eq:lambda}, and restoring far lines only reduces the
bounds. Use the prefix comparison with
\[
 \xi_\pm=\lambda_\pm+h_*/4\le n/97 .
\]
Start with consistent pencils. After charging the extreme sums to row
restorations, clipping gains at least $h_*/4$ per bit on average in doubled
score. At most $2h_*^2$ is available by~\eqref{eq:routed}, so at most $8h_*$
bits change. The row colour alone protects original queens on matching axes
during both tail normalisations.

By~\eqref{eq:prefix} the remaining widths in each direction are at most
$4\xi_\pm+1$ at the sum, $6\xi_\pm+2$ at zero and $2\xi_\pm+2/3$ at each outer
difference. Allow one extra integer per band. The number of original pencil
errors relevant on matching axes is at most
\[
 8h_*+14(36h_*+h_*/2)+2+4+8/3+4\le519h_*+13 .
\]
To account for sampling the ideal pencils at the centres use $s<n$ and
$\rho<-n/3$ or $0\le\rho<n/3$. At a threshold with fractional part $f$, the two
flanking lines of centres contribute at most $n(f^2+(1-f)^2)/2$ in area, by the
two possible corner triangles. This includes integral thresholds with either
tie rule. Summing over the four thresholds costs at most $2n$.

Let $B_0$ measure actual occupied points missing in their own reference colour.
Each unit of axis error costs at most $n/2+E$ by the opposite axis count. For a
changed pencil bit count only candidates of its actual colour on matching axes.
Its reference row half pulls back to a column interval of length at most $n/2$,
containing at most $n/4$ of that colour. Integer pencil lines match whole unit
intervals, so including sampling gives
\[
 B_0\le n\left(\frac{51}{100}E+\frac{519h_*+13}{4}+2\right).
\]
By total mass the reverse discrepancy is at most $B_0+2h_*^2$. Consequently
$\mathcal D\le n(289h_*+11)$. When $m<T$ we have $h_*>1$. When $m=T$ use
$17n/3$ and $h_*\ge1/2$. This proves the smaller constant.

\emph{Larger deficits.} For $n/545\,000<h_*\le n/2000$ repeat the initial
comparison of Lemma~\ref{lem:entry}, allowing $d=0$ when $n=N$. Each colour
retains at least $21k^2-f$ queens with $f=42dk+h_*^2$. By Paper~I's bound (i)
each has at least $11k/2$ lines on each axis. Each weight $w$ at the minimising
price satisfies $w(11k/2)^2\le U\le21k^2+1$ by giving that colour both pencils.
Thus both weights are at least $1/4$. If $C$ is the total retained,
$C/4+(21k^2-f)/2\le U$. The original occupied area $P$ therefore satisfies
\[
 P\le42k^2+2f+4+48kd+4d^2\le 0.292n^2 .
\]

Average over the eight ideal orientations. Of the 576 triangles used above, 112
are always vacant. Each of the others sees both colours since a half turn
exchanges them. On an occupied point outside the always vacant area, the
average contribution to $2U_s+U_o$ is thus at least $3/8$. It follows that
\[
 \mathcal D\le P+7n^2/24-\tfrac38(P-7n^2/36)\le 0.548n^2.
\]
For $h_*>n/2000$ use $n^2$. Both estimates give $\mathcal D\le300\,000\,nh_*$.
\end{proof}

\section{Half rows and arbitrary columns}\label{sec:half}
Fix an even $n\ge2$. Colour the first $h=n/2$ rows white and the rest black.
Let $C$ be the set of white columns, $c=|C|$, $j=|c-h|$ and $p_C=1-c/n$. Recall
$R(n)=2T+\ind_{12\nmid n}$.

\begin{theorem}[Prescribed price]\label{thm:half}
For any column set $C$ and any pencils,
\begin{equation}\label{eq:half}
 2\big(p_CW_++(1-p_C)W_-\big)\le R(n)-j^2/144 .
\end{equation}
Consequently $\max_C U=\max_C V(p_C)=R(n)/2$ in count units. Every maximising
column set for either problem is balanced.
\end{theorem}
Indeed, the two completions of Section~\ref{sec:counts} attain the lower bound
on the maxima, and $R(n)\le2T+1$ gives Theorem~\ref{thm:restrictions}(i).
For~\eqref{eq:half} we may take $c=h-j$ by exchanging colours and reflecting
rows. Counting candidates alone bounds the left side by $2(h^2-j^2)$.

We sample a small board that retains the row split. The sampled column colours
may depend on the column offset alone, a restriction we exploit when
averaging over the rows.

\subsection{Sampling after trimming}
Write $n=12k-2d$ with $-2\le d\le3$ integral and $a=|d|$. First take
$k\ge\max(1,2a)$. Use $m'=12$ slots for $d\ge0$ and $m'=14$ otherwise.
Translate the board to $[b,m'k-b)^2$ with $b=(m'k-n)/2$. For independent
uniform $x,y\in\{0,\ldots,k-1\}$, sample columns $ik+x$ and rows $rk+y$ in this
square. White rows have $r<m'/2$. The binary mask $R$ marks white columns by
ones and all other slots, including inactive ones, by zeros. Its population
$I=|R|$ has mean $c/k=6-(d+j)/k$.

Let $X=x+U_0$, $Y=y+V_0$ for independent uniform shifts $U_0,V_0\in(0,1)$.
Define the carries $H=\ind_{X+Y>k}$, $J=\ind_{X<Y}$. In this section the signed
pencil uses column minus row, and $x$ denotes the column residue. Concatenate
two binary words indexed by $0\le s<2m'$, reading the colours on lines
\[
 sk+x+y-Hk,\qquad (s-m')k+x-y+Jk.
\]
Fix arbitrary labels on unused lines. In the concatenation $Z$, cell $(i,r)$
reads bits $i+r+H$ and $3m'+i-r-J$, precisely its physical diagonals. Hence the
sampled agreement counts $w_\pm$ satisfy $\EE w_\pm=W_\pm/k^2$, with $\EE$
denoting expectation.

Each pencil word separately is independent of either integer residue and hence
of its band and mask. Indeed, for fixed shifts put $u=\ind_{U_0+V_0>1}$ and
$v=\ind_{U_0<V_0}$. The base indices are
\[
 ((x+y+u)\bmod k)-u,\qquad ((x-y-v)\bmod k)+v .
\]
Varying either residue permutes a fixed set of $k$ indices. This independence
may fail after conditioning on the carries.

\paragraph{Bands and reflections.}
Partition $[0,k)$ symmetrically into intervals with integer endpoints, called
bands and numbered $0,\ldots,s_0$ from the left. Let $\xi,\zeta$ be the band
indices of $X,Y$ and $P=(\xi,\zeta,H,J)$. Left and right strips of width $a$
determine the active slots. For 12 slots omit slot 0 on the left and 11 on the
right. For 14 slots retain 1 through 12 everywhere and add 13 on the left and 0
on the right. Put $g=R_{\rm first\ active}-R_{\rm last\ active}$ and reflect
columns to ensure $\EE g\ge0$. Use a range $[\ell,u]$ containing $\EE g$,
either $[0,1]$ or one of the two subintervals cut at $3/4$.

Exchanging $X,Y$ preserves the sum word and sends $P$ to $(\zeta,\xi,H,1-J)$.
Replacing them by $k-Y,k-X$ preserves the signed word and sends $P$ to
$(s_0-\zeta,s_0-\xi,1-H,J)$. Both transformations preserve measure. Write
$\sigma_i$ for the involution appropriate to bit $i$.

\subsection{The common verification rule}\label{sec:halfproof}
Each price table, or \emph{panel}, covers a point, segment or triangle of
parameters. Write $\lambda_v$ for the barycentric weights. Both the band
probabilities $p_b=\PP(\xi=b)=\PP(\zeta=b)$ and the population deficit
$f=(d+j)/k$ are affine, with vertex values $p_{b,v}$ and $f_v$. Set
$F_v=I-6+f_v$ and $T_i=2(Z_i-z_i^0)$, centring at
\[
 z_i^0=\begin{cases}
 \ind_{i<m'}& i<2m',\\
 \ind_{\{3m'-4\le i<3m'\}\,\cup\,\{i\ge3m'+4\}}&i\ge2m'.
 \end{cases}
\]
To each vertex reward add a linear combination of the following tests, with
nonnegative coefficients in the last two rows. Here $P_0$ ranges over possible
band and carry records.
\[
\begin{array}{ll}
\toprule
\text{Price key}&\text{Test}\\ \midrule
\texttt{mean},\ \texttt{f}&F_v,\quad F_vT_i\\
\texttt{x},\ \texttt{y}&(\ind_{\xi=b}-p_{b,v})T_i,\quad
                         (\ind_{\zeta=b}-p_{b,v})T_i\\
\texttt{swap}&(\ind_{P=P_0}-\ind_{P=\sigma_iP_0})T_i\\
\texttt{lo},\ \texttt{hi}&g-\ell,\quad u-g\\
\texttt{plus},\ \texttt{minus}&(g-\ell)\ind_{Z_i=c'},\quad
                    (u-g)\ind_{Z_i=c'}\quad(c'=0,1)\\
\bottomrule
\end{array}
\]
Interpolate the entire adjusted rewards. Swap terms cancel by the involutions
and the last two rows have nonnegative expectations by separate independence.
For each bit let $A_v$ be its \texttt{f} price and $B_{b,v}$ the sum of its two
band prices. Require
\begin{equation}\label{eq:drift}
 (f_v-f_r)(A_v-A_r)
   =\sum_b(p_{b,v}-p_{b,r})(B_{b,v}-B_{b,r})
\end{equation}
for every pair of vertices. Indeed, by separate independence the expected
\texttt{f}, \texttt{x} and \texttt{y} terms have zero diagonal coefficients.
For $v\ne r$ the coefficient of $\lambda_v\lambda_r$ is the difference
in~\eqref{eq:drift} times $\EE T_i$, hence zero. Only the scalar \texttt{mean}
prices $M_v$ require a correction to the target, namely
\begin{equation}\label{eq:phi}
 \Phi=\sum_{v,r}\lambda_v\lambda_r M_v(f_v-f_r).
\end{equation}
Balanced panels have constant $M_v$, so $\Phi=0$.

\paragraph{Order of maximisation.}
Fix the bands, column mask, carries and vertex. Maximise over $Z$
by~\eqref{eq:cut}, since cell rewards are nonnegative and the added terms
affine in $Z$. Next integrate over $Y$ before maximising over $R$.

For the relative position $z$ of $X$ in its band, $H$ is determined by
$\xi+\zeta>s_0$ unless $\xi+\zeta=s_0$, when $H=1$ has share $z$. Likewise $J$
is determined by $\xi<\zeta$ unless $\xi=\zeta$, when $J=1$ has share $1-z$. If
both are undecided, the shares of $00,11$ are each $\min(z,1-z)$ and those of
$01,10$ are $(1-2z)_+,(2z-1)_+$. For a unit band the mask is fixed, so one may
average first, giving halves for one undecided carry and quarters for two.

Weight the vertex maxima by row-band probabilities and conditional shares.
Summing gives a homogeneous quadratic in the $\lambda_v$. Combine both orders
of each mixed monomial before maximising its coefficient over masks. This
bounds the sum since all monomials are nonnegative. On each half of the band
the shares are affine in $z$, so the chord between endpoint maxima bounds even
a varying mask. Integration weights $z=0,1/2,1$ by $1/4,1/2,1/4$. Summing with
the column-band probabilities gives a homogeneous cubic upper bound. Zero-width
bands contribute nothing.

\subsection{Balanced columns}\label{sec:balanced-half}
First let $d\ne0$, $j=0$. Put $L=2a$, $\theta=L/k$. Use a unit band for each of
the first and last $a$ residues and a central remainder. The outer
probabilities are $\theta/L$ each. The vertices are $\theta=0,1$, with
$f=d\theta/L$. Use both ranges for $\EE g$. For $d=3$ in the high range also
fix the two actual bits $R_3(x=1),R_8(x=k-2)$ in four branches. This constrains
only the two corresponding unit bands.

The vertex reward is $(1+\beta_v)w_++(1-\beta_v)w_-$, where the \texttt{tilt}
price satisfies $|\beta_v|\le1$. The tilt is zero in the four branches with
fixed bits. Otherwise a half turn with colour exchange preserves the row
convention, balance and $\EE g$, hence the table. The tilted totals average to
the untilted total. It suffices to bound each strictly below $R(n)+1$.

Write $E_d=2(\fl{7d^2/12}+1)$, so $R(n)+1=42k^2-14dk+E_d$. For all thirteen
tables, the coefficient of $(1-\theta)^{3-i}\theta^i$ is bounded above by
\[
 42\binom3i-\frac{14d}{L}\binom2{i-1}
          +\frac{E_d}{L^2}\binom1{i-2},
\]
strictly for $i=2,3$, with out-of-range binomial coefficients zero. This is the
target divided by $k^2$. Since $\theta>0$ the comparison is strict. Integrality
yields $W_++W_-\le R(n)$. At $d=0$ take the constant coefficient of the $d=1$
tables. Only the central band is present, and its mean population is six,
giving $42k^2$ directly.

\subsection{Unbalanced columns}
Take $j>0$, and put $\sigma=1$ for $d\ge0$, $-1$ otherwise. Use $\alpha=a/k$,
$t=j/k$, $L=1-\sigma\alpha/6$, so $f=\sigma\alpha+t$ and $h=6kL$. For $t\ge9/2$
the area bound suffices by $h\le13k/2$ and $R(n)\ge7h^2/6-1/2$. Otherwise
multiply the desired inequality by $L/k^2$. It suffices to
bound the expected reward
\begin{equation}\label{eq:unbal}
 (L+t/6)w_++(L-t/6)w_-
\end{equation}
by $L(42-14\sigma\alpha+P_d\alpha^2-t^2/144)$, where $P_0=P_{\pm1}=1$,
$P_{\pm2}=5/4$, $P_3=11/9$. The domains split according to $j$.
\begin{enumerate}[leftmargin=2em]
\item For $j\ge a$ replace $P_d$ by the lower bound 1. For either sign the polygon
$0\le\alpha\le1/2$, $\alpha\le t\le9/2$ is covered by eight triangles. The
scripts \texttt{half/domains.py} and \texttt{half/checks.py} verify
containment, disjoint interiors and total area $17/8$ for each sign. Closedness
ensures coverage of the boundary. The first triangle has vertices
$(0,0),(1/4,1/4),(0,1/2)$.
\item For $(d,j)=(2,1),(-2,1),(3,2)$ take the segment from the origin
to $(a/K,j/K)$ with $K=2(a+j)$. This leaves only sides $44,52,56,64$ at $j=1$
and $66,78,90,102$ at $j=2$. For $(d,j)=(3,1)$ take the segment
ending at $(1/2,1/6)$.
\end{enumerate}
The first triangle and the first three segments use left band widths $\alpha,t$
in units of $k$, followed by the central remainder and the reflected widths.
Where $j=1$ on these segments the $t$ bands are units. Other triangles use the
single left width $\alpha$. The final segment uses three unit bands on each
side. Split the range of $\EE g$ at $3/4$ on the first triangle and the
segments. In the high range of the final segment fix the same two bits as for
balanced columns, and when both are one fix $R_3(x=2)$ too. All
five branches are checked.

For each unordered triple of vertices the cubic coefficient is bounded by
summing the following over distinct orders $(v,r,s)$
\[
 L_v\left(42-7\sigma(\alpha_r+\alpha_s)+P\alpha_r\alpha_s-
                     t_rt_s/144\right)+M_v(f_v-f_r),
\]
with $P$ chosen as above. This is the target plus~\eqref{eq:phi}, homogenised
using $\sum_v\lambda_v=1$.

\paragraph{Remaining sizes and verification.}
Through side 14 enumerate all column masks directly. The other even sides with
$k<2a$ are $16,18,20,28,30,32,40,42,54$. Together with the eight exceptions
above, after the area test these give 94 pairs with $j>0$. Take $k=\ce{n/12}$
except at 52 and 64 where $k=\fl{n/12}$, recalculate $d=6k-h$, and use a point
panel with unit bands. Read active slots from the translated interval. For
$j>0$ use the actual weights $1\pm j/h$ and target $(R(n)-j^2/144)/k^2$. For
$j=0$ on the nine sides use both ranges for $\EE g$ and the strict target
$(R(n)+1)/k^2$.

The balanced check in \texttt{half/bounds.py} uses $3\,779\,170$ cuts. For the
unbalanced panels \texttt{half/compare.py} and \texttt{half/checks.py} use
$13\,726\,720$ cuts in the full replay and test 322 coefficient inequalities,
including point domains. The common solver \texttt{half/flow.cpp} checks
capacities, flow conservation, cut equality and the score on the actual bits.
This proves Theorem~\ref{thm:half}.

\section{Finding an orientation by shared diagonals}\label{sec:orient}
For Theorem~\ref{thm:restrictions}(ii) we need to control both pencils where
they meet a thin border (Figure~\ref{fig:border}A). We first use shared
diagonals to select an orientation. The same argument bounds the total number
of agreements on balanced axes, as used in Section~\ref{sec:global}.

\subsection{The comparison square}
In Sections~\ref{sec:orient}--\ref{sec:border} use side $N=12k$ and the
quartered rows of~\eqref{eq:quarter}. Here $x$ refers to rows and $y$ to
columns. A mask encodes white by one, with bit zero least significant. For
independent uniform residues $a,b\in\{0,\ldots,k-1\}$ set
\[
 x=(a+6/13)/k,\quad y=(b+3/13)/k,\quad
 h=\ind_{x+y>1},\quad \ell=\ind_{x<y},\quad
 s=x+y-h,\quad d'=x-y+\ell .
\]
These shifts avoid ties without changing the integer carries. Read masks $R,C$
on rows $ik+a$ and columns $jk+b$, $0\le i,j<12$. The sum and difference words
$S,D$ have 24 bits each. Read bit $t$ on sum $\fl{k(t+s)}$ or difference
$\fl{k(t-12+d')}$ respectively, filling missing lines arbitrarily. Let $K,K_N$
count agreements in the sample and on the square. From here on
$q$ denotes the deficit
\begin{equation}\label{eq:sample}
 K=\sum_{i,j}\ind_{\{R_i=C_j=S_{i+j+h}=D_{12+i-j-\ell}\}},
 \quad \EE K=K_N/k^2,\qquad q=42-\EE K .
\end{equation}
Each pencil observation, including its residue, is independent of either axis
separately. With one axis fixed, the other residue runs through a complete set
and so does each pencil residue.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\footnotesize,text=pqInk,>=Stealth,
  side/.style={draw=pqInk,line width=.48pt},
  head/.style={font=\footnotesize\bfseries,anchor=west,inner sep=0pt}]
  \node[head] at (0,6.05) {A\quad Symmetric borders};
  \node[head] at (8.05,6.05) {B\quad The twelve triangles};
  \draw[pqInk!30] (7.46,.12)--(7.46,6.16);
  \begin{scope}[shift={(.04,.96)},x=7.2mm,y=7.2mm]
    \draw[draw=pqTeal,fill=pqTeal!16,line width=.55pt] (0,0) rectangle (6,6);
    \draw[fill=pqBlue,side] (.51,.51) rectangle (5.49,5.49);
    \draw[fill=white,side] (1.02,1.02) rectangle (4.98,4.98);
    \foreach \i in {0,5.49}\foreach \j in {0,5.49}
      \fill[pqTeal!27] (\i+.02,\j+.02) rectangle ++(.47,.47);
    \draw[pqInk!42,dash pattern=on 2pt off 1.9pt] (3,1.07)--(3,4.93)
        (1.07,3)--(4.93,3);
    \fill[pqInk] (3,3) circle[radius=1.25pt];
    \foreach \x/\y/\lab in {6/5.71/{12k+2d},5.49/4.83/{12k},4.98/3.95/{12k-2d}}{
      \draw[pqInk!74] (\x,\y)--(6.36,\y);
      \node[right] at (6.36,\y) {$\lab$};
    }
    \draw[<->,pqAmber,line width=.65pt,>={Stealth[length=2.8pt]}] (5.49,1.52)--(6,1.52);
    \draw[<->,pqAmber,line width=.65pt,>={Stealth[length=2.8pt]}] (4.98,1.52)--(5.49,1.52);
    \node[pqAmber,above] at (5.24,1.59) {$d$};
    \node[pqAmber,below] at (5.74,1.45) {$d$};
    \node[anchor=west] at (6.36,2.39) {$1\le d\le3$};
    \node[anchor=west] at (6.36,1.61) {on each side};
  \end{scope}
  \node at (3.58,.28) {$14dk$ reference agreements per border};
  \begin{scope}[shift={(9.32,.96)},x=7.2mm,y=7.2mm]
    \coordinate (O) at (3,3);
    \foreach \a/\b/\c/\d/\s/\t/\tone in {
       0/6/0/0/1/3/pqBlue,0/0/6/0/3/1/pqTeal,
       6/0/6/6/5/3/pqBlue,6/6/0/6/3/5/pqTeal}{
      \fill[\tone!24] (\a,\b)--(\c,\d)--(O)--cycle;
      \fill[\tone!44] (\a,\b)--(\c,\d)--(\s,\t)--cycle;
      \draw[pqTeal,line width=.55pt] (\a,\b)--(\s,\t)--(\c,\d) (\s,\t)--(O);
      \fill[pqAmber] (\s,\t) circle[radius=1.6pt];
    }
    \draw[side] (0,0) rectangle (6,6) (0,0)--(6,6) (0,6)--(6,0);
    \node[below left] at (0,0) {$0$};
    \node[below] at (6,0) {$1$};
    \node[left] at (0,6) {$1$};
    \draw[->,side] (0,0)--(6.7,0) node[right] {$x$};
    \draw[->,side] (0,0)--(0,6.45) node[right] {$y$};
    \node[font=\scriptsize] at (3,.55) {$(0,0)$};
    \node[font=\scriptsize] at (3,5.45) {$(1,1)$};
    \node[left] at (-.09,3) {$(0,1)$};
    \node[right] at (6.09,3) {$(1,0)$};
  \end{scope}
  \node at (11.55,.28) {$h=\ind_{x+y>1},\qquad \ell=\ind_{x<y}$};
\end{tikzpicture}
\caption{The two scales of the comparison. In A either shaded ring has width
$d$ on all four sides, exaggerated for clarity. Its $14dk$ reference agreements cancel the linear change in $2\gamma n^2$. In B the diagonals divide
the offset square into four regions labelled $(h,\ell)$. Joining each
centroid to its three vertices gives twelve triangles of area $1/12$.}
\label{fig:border}
\end{figure}

Compare the masks with the lists
\begin{equation}\label{eq:lists}
\begin{aligned}
 \mathcal R&=\{455,399,903,231,483,195,199,227,391,451,463,487,911,967,975\},\\
 \mathcal C&=\{63,31,127\}.
\end{aligned}
\end{equation}
The first member of each is the corresponding Ainley mask. Call a mask outside
its list exceptional.

\begin{lemma}[Orientation]\label{lem:orientation}
Suppose the two axes are balanced, so each has $6k$ white lines. Then $q\ge0$.
If $k\ge2$ and $1120q<1/7$, there is an orientation in which each axis has
exception probability at most $1232q$.
\end{lemma}

\subsection{Blocks of mean six}
Balance fixes the mean population of each mask at six. We decompose its law
into blocks with this same mean. Keep masks of population six as singletons.
Let $\mu_-,\mu_+$ restrict the observation law to populations $I_-<6<I_+$
respectively. Put $u=6-I_-$, $v=I_+-6$ and $M_0=\int u\,d\mu_-=\int v\,d\mu_+$.
If $M_0>0$, pair a low and a high observation in a mixed block with measure and
member probabilities
\[
 \frac{u+v}{M_0}\,d\mu_-\,d\mu_+,\qquad
 \frac{v}{u+v},\quad\frac{u}{u+v}.
\]
Integrating out the unused observation restores the original law. Choose the
blocks and members independently on the two axes.

Treat a mixed block as two rows. Reflect its axis if the offsets sum to more
than one, then exchange colours if the first member in spatial order has high
population. In this frame the low member comes first and the offsets satisfy
$x<z$, $x+z<1$. Tag a pencil residue $\theta$ by
$\ind_{\theta<x}+\ind_{\theta<z}$. For a member of population
$I$ in this frame charge
\[
 H=(6-I)\big(F(S,s)+F(D,d')\big),
\]
where the price $F$ depends on the mixed mask pair, the pencil word and the
tag. Singletons pay zero. For the column charge transpose the square, reversing
$D$ and replacing $d'$ by $1-d'$. Reflecting the opposite axis interchanges the
two price arguments. Conditional on one block the opposite member has its
original law, so each pencil has the same distribution at both members. The
charges average to zero since $vu-uv=0$.

Let $H_R,H_C$ be the charges and $L=490\,176\,000$. Average over member choices
at fixed blocks, denoting the average by a bar, and put
\begin{equation}\label{eq:margin}
 g=-\frac{1}{4L}\overline{\big(4L(K-42)+H_R+H_C\big)} .
\end{equation}
Whenever a block is mixed, \texttt{orientation/check.cpp} gives $g\ge0$. For
two singletons $g=42-K\ge0$ by the contact calculation of Paper~I,
Theorem~5.1(i), independently checked below. Thus $q=\EE g\ge0$.

For fixed $x,z$ and opposite offset $y$, record $2h+\ell$ and the two tags at
each member. Splitting at $x,z,1-z,1-x,z-x,1-z+x$ gives thirteen possible
records over all $x,z$. In \texttt{orientation/check.cpp} the difference tag
$j$ is stored as $2-j$ in the record. For two mixed blocks combine two records
in each direction. At each corner of this rectangle the sum carries agree and
the difference carries are opposite. Allow both relative colour choices,
reversing the opposite member weights on colour exchange. This leaves 592
rectangles on 144 corner types, possibly including unrealisable cases. A
singleton needs just one record. Fixing at most two marked bits per word and
price makes the prices linear. Maximise each corner by Section~\ref{sec:cut}
and sum with the member weights. Retain all comparisons
that can have $g\le1/160$.

\subsection{A test on two pencils at once}
The corner bounds allow separate choices of pencils. We now exploit a
constraint linking them. Fix a mixed row block and in its frame put
\[
 V(y)=(S_x,D_z),\qquad \sigma y=(y+z-x)\bmod 1 ,
\]
where the subscripts specify the row used with $y$. Keep the tags and bits 5
through 18. The crucial identity is
\begin{equation}\label{eq:joint}
             V(\sigma y)=(S_z,D_x).
\end{equation}
The sum residue increases by $z-x$, the difference residue decreases by the
same amount, and the shift permutes the opposite offsets. Hence every function
of this joint state has equal means at the two ends of~\eqref{eq:joint},
conditional on the row block.

For each normalised mixed mask pair build a directed graph containing all
transitions~\eqref{eq:joint} with $g\le1/160$. The excess of the weighted sum
of corner maxima above the cutoff bounds each corner's weighted loss. A
residual arc of capacity greater than the remaining allowance cannot cross the
cut. For every qualifying assignment of marked bits enumerate the projections
satisfying these implications, allowing extra edges. Take both opposite members
in turn. If $J$ swaps components, include $Jv'\to Jv$ with $v\to v'$ to allow
reflection of the opposite axis. This fixes the frame independently of the
opposite block.

The graph will enforce a common choice of axis classes and signs. Classes are
named by masks, with partners $455,63$ and $175,1365$ in either order. Each
named mask as a singleton has positive sign in its class and its reversal has
negative sign. Class 455 also admits $399,903,231,483$ and their reversals with
the same convention. Among normalised mixed pairs,
\texttt{orientation/paths.py} assigns $(3968,4064)$ to 63, $(3408,3924)$ to 175
and 33 further pairs to 455. The rest are unclassified. Both members of each
classified pair are closer in Hamming distance to the same choice of class mask
or reversal, which determines the sign. Undo normalisation to recover physical
signs. Each class mask reverses to its complement.

A compatible comparison requires partners and excludes singleton variants
against mixed blocks. Predict positive signs by the following bits, where
$\maj$ denotes majority and $\oplus$ exclusive or.
\[
\begin{array}{c|cccc}
\text{Class}&455&63&175&1365\\ \hline
\text{Bit}&\maj(S_8,S_9,1-S_{14})&S_6&
 \maj(S_9,S_{10},1-S_{13})&h\oplus\maj(1-S_9,S_{10},S_{13})
\end{array}
\]
For two singletons \texttt{orientation/crosscheck.py} pairs opposite candidates
sharing a diagonal. Each disjoint pair costs at least one of the 72 candidates.
Among $111\,628$ unordered mask pairs up to reversal, this leaves at most 41
agreements except for the five pairs of 63 with positive class 455 and the pair
$(175,1365)$, all bounded by 42. Try both reversals per axis and both sum
carries. Force a wrong prediction by fixing its bit or any two wrong majority
votes. Discard inconsistent cells and pair conflicts again. All 208 tests give
at most 41. Transposition preserves sums and the difference carry
merely shifts indices.

In a compatible comparison penalise a mixed block by one if either member or an
opposing singleton fails its prediction under any independent reflections. A
mixed opponent checks its own sign. The tests commute with colour exchange. For
incompatible classes penalise the mixed block against a singleton. For two
mixed blocks penalise both if both are classified, otherwise each unclassified
block, except that $(15,255)$ defers to a different unclassified block. At
least one side pays. All remaining penalties are zero.

For each graph the check supplies a function $0\le P\le3$ such that
\[
 \text{penalty}(v,v')\le P(v)-P(v')
\]
on every edge. Starting at zero, raise $P(v)$ at each violation, then verify
all inequalities directly. There are $193\,403$ edges in $6\,293$ nonempty
graphs. Use zero on unused vertices and for singletons. Call a sample good if
$g\le1/160$ and it pays no penalty on either side. Writing $P_R,P'_R$ and
$P_C,P'_C$ for the potentials before and after the two transitions,
\[
 \ind_{\{\text{not good}\}}\le
 P_R-P'_R+P_C-P'_C+7\ind_{\{g>1/160\}},
\]
since on the exceptional event the two differences cost at most six.
By~\eqref{eq:joint} the differences integrate to zero. Thus the failure
probability is at most $7\cdot160\,\EE g=1120q=: \eta$.

\subsection{Selecting the signs}
There are four possible ordered types with disjoint classes on each axis. Let
$\alpha_i,\beta_i$ be the probabilities that the row and column blocks
respectively belong to the classes of type $i$. Independence gives
$\sum_i\alpha_i\beta_i\ge1-\eta$. Some $\alpha_i$ is at least
$1-\eta$, and for that type
\[
 1-\eta\le\alpha_i\beta_i+(1-\alpha_i)(1-\beta_i)
\]
forces $\beta_i\ge1-\eta$ as well. Put $a'=1-\alpha_i$, $b'=1-\beta_i$. Since
$a',b'\le1/4$, we have $3(a'+b')\le4\eta\le1$ and $12a'b'\le a'+b'$. Hence
$10a'b'\le a'+b'-2a'b'\le\eta$. All good samples of other types have mass at
most $a'b'$, so the chosen type is good with probability at least $1-\xi$,
where $\xi=11\eta/10$.

Transpose if necessary. The alternating type $(175,1365)$ would predict $h$
from the sign of the 1365 column and the sum word alone. Couple two uniform
columns separated modulo one by $\omega=\fl{k/2}/k$, at the same uniform sum
residue $s$. For fixed columns the predicted exclusive or of the carries is
constant, since the common majority bit cancels. The actual carries test $s<y$
at the two columns, so they differ with probability $\omega$ or $1-\omega$. The
prediction error gives $2\xi\ge\omega\ge1/3$, impossible.

For the remaining type $(455,63)$ both sign predictions use the sum word alone,
which is independent of either block separately. The success probability on
each axis is at most the larger sign mass in its class. Reflect to make these
two majority signs positive. The positive classes have supports contained
in~\eqref{eq:lists}, as the mask check verifies. This proves
Lemma~\ref{lem:orientation}.

\section{Quadratic stability on 42 diagonal slots}\label{sec:transport}
Fix an orientation and use~\eqref{eq:sample}. Let $X$ be the number of axis
disagreements with~\eqref{eq:quarter} divided by $N$. Concatenate $S,D$ and let
$\xi_t$ indicate a disagreement at bit $t$. We need only
the 42 slots in six bands
\begin{equation}\label{eq:bands}
 [0,12),\quad[12,24),\quad[27,32),\quad[32,36),\quad[36,40),\quad[40,45).
\end{equation}
Set $Y=\EE\sum_t\xi_t$ over these slots. In physical indices $kY$ counts errors
on sums $0\le i+j<2N$ and differences $-9k\le i-j<9k$, including a possible
dummy sum. Put $b_k=128/k^2$ for $k<416$ and $64/k^2$ otherwise.

\begin{theorem}[Axis and pencil stability]\label{thm:transport}
For balanced axes and $q\le1/12500$ there is an orientation with
\[
                  X^2/9+Y^2/18432\le q+b_k .
\]
\end{theorem}

For $k=1$ use $X\le2$ and $Y\le42$. Otherwise Lemma~\ref{lem:orientation} gives
an orientation with both exception probabilities at most $1/10$. We prove a
moment estimate assuming only these probability bounds, so that it still
applies after cropping unbalances the axes.

\subsection{Weighting the errors by distance}
Let $I=|R|-6$, $J=|C|-6$ be the excess white populations, with means $\mu,\nu$.
Put $\lambda=|\mu|+|\nu|$. Let $e_R,e_C$ indicate exceptions with probabilities
$r,c$, and put $e=r+c$. Write $A$ for the expected total number of edited bits
on listed masks, counting zero for an exceptional mask. Weighting each edit by
its distance from its switch in units of $k$ lines gives $L_1$. On listed masks
only row slots $2,3,5,6,8,9$ and column slots $5,6$ can change. At offset
$\theta$ the distance is $\theta$ just after a switch and
$1-\theta$ just before.

Let $M_1$ be the expected sum of pencil errors weighted by distance to the
nearer endpoint of their band in~\eqref{eq:bands}. For slot $t$ in $[l,u)$ this
distance is $\min(t+\theta-l,u-t-\theta)$. In \emph{both} moments use the
midpoint $(i+1/2)/k$ at residue $i$, irrespective of the small shifts
in~\eqref{eq:sample}. For the signed vectors $\psi,\chi$ (blocks \texttt{p,c}
of \texttt{transport/fields.txt}) put
$Z=(\mu\psi+\nu\chi)\cdot\EE\xi$. The key bound is
\begin{equation}\label{eq:moments}
 \frac{L_1}{81}+\frac{M_1}{768}+\frac e{10}+Z
       \le q+\mu\nu+2\lambda e+b_k .
\end{equation}

To deduce stability, spread each observation uniformly across its residue cell.
This preserves the axis moments and by concavity can only decrease the pencil
moment. Filling from an endpoint gives minimum moment $a^2/2$ for mass $a$ at
density at most one. Cauchy's inequality on eight axis slots and
twelve half bands gives
\[
 L_1\ge A^2/16,\quad M_1\ge Y^2/24,\qquad 12X\le A+12e .
\]
By inspection of~\eqref{eq:lists}, $A\le4$. Since $e\le1/5$, expansion yields
$X^2/9\le A^2/1296+13e/135$. It follows from~\eqref{eq:moments} that
\begin{equation}\label{eq:signed}
 \frac{X^2}{9}+\frac{M_1}{768}+Z+\frac e{270}
           \le q+b_k+|\mu\nu|+2\lambda e .
\end{equation}
This gives Theorem~\ref{thm:transport} on taking $\lambda=0$.

\subsection{The twelve triangles}
To prove~\eqref{eq:moments} we let prices vary across lines while controlling
their average along each line. In Figure~\ref{fig:border}B the diagonals divide
the offset square into four carry regions. Join each centroid to the three
vertices. In sixths the centroids are $(1,3),(3,1),(5,3),(3,5)$,
counterclockwise from the left. A determinant test modulo 13 excludes shifted
grid points on edges.

Now index triangles by $t$. In units of $1/4096$ the table gives a pencil
vector $g_t$, prices $u_t,v_t$ on listed masks and nonnegative vectors
$\beta_R,\beta_C$ (blocks \texttt{br,bc}). Associate to each mask
$B_t,f,\delta$, only the first depending on $t$. On listed masks take
$B_t=-u_t$ or $-v_t$ and $f=\delta=0$. On exceptions require $|f|\le2$,
$\delta\ge1/8$. Set
\[
 w=g_t+I\psi+J\chi-e_R\beta_R-e_C\beta_C .
\]
The check in \texttt{transport/stars.cpp} gives, pointwise,
\begin{equation}\label{eq:stars}
\begin{aligned}
 &K-42-IJ+w\cdot\xi+f(R)J+f(C)I\\
 &\qquad\le B_t(R)+B_t(C)+10e_Re_C\big(\delta(R)+\delta(C)-1/4\big).
\end{aligned}
\end{equation}

Verify~\eqref{eq:stars} by the number of exceptional masks.
\begin{itemize}[leftmargin=1.45em]
\item With none, check all 540 cases by cuts.
\item With one, choose $f$ and a floor for $B_t$. Maximise the left
side less the listed opponent's $B_t$ over listed opponents and pencils. Take
the larger of this maximum and the floor as $B_t$, and let $-\delta$ be its
largest section average along the axis, defined below. The verifier checks the
resulting bounds independently of how $f$ and the floor were chosen.
\item With two, simultaneous reversal and complementation of both axes
and both pencil words halves the calculation after a symmetry check. Of
$100\,221\,198$ cases, $95\,535\,414$ follow by counting equal-colour axis
pairs ($K\le72+2IJ$) and bounding $w_j\xi_j$ by $(w_j)_+$. For the rest use
cuts and score the recovered pencil words directly.
\end{itemize}

Put $a_R=\EE(e_R\delta(R))$ and similarly for $a_C$. By independence of the
axes the last term of~\eqref{eq:stars} averages to
\[
 10\big((a_R-r/8)c+(a_C-c/8)r\big)\le a_R+a_C-e/8 .
\]
The $f$ terms cost at most $2\lambda e$ and $\EE(IJ)=\mu\nu$. Each pencil
separately is independent of each axis. Thus the signed prices contribute $Z$
in expectation, and replacing $e_R,e_C$ in $w$ by $1/10$ gives a lower bound in
expectation. It remains to average the listed prices, the exceptional $B_t$ and
$g_t-(\beta_R+\beta_C)/10$.

\subsection{Uniform averages on the integer grid}
Fix one projection $x,y,s,d'$ and vary $y$ in the first case, $x$ otherwise. On
each triangle the absolute Jacobian is one, so for continuous uniform offsets
the section length equals the conditional probability. Vertex projections lie
in sixths. Hence sections are affine on each open sixth and it suffices to
check both one-sided limits against the following bounds.
\begin{itemize}[leftmargin=1.45em]
\item Listed prices average at least the total distance of that mask's
edits divided by 64. Exceptional $B_t$ averages at most $-\delta$.
\item Each adjusted pencil price averages at least the distance to
the nearer band endpoint divided by 768.
\end{itemize}
The targets too are affine on each sixth. On the integer grid
\texttt{transport/project.py} replaces 64 by 81 and controls rounding as
follows. For the respective projections take shifts $j/13$ in grid units with
$j=6,3,9,3$. For residue $i$ in open sixth $p$, $0\le p<6$, write
\[
 z=6(i+j/13)-pk,\qquad w'=k-z .
\]
Both are positive and nonintegral. With $S_0=72$ the translations
\[
 (k,i)\mapsto(k+S_0,i+pS_0/6),\quad
 (k,i)\mapsto(k+S_0,i+(p+1)S_0/6)
\]
increase $w'$ or $z$ alone by $S_0$. Inverse translations reduce each pair
uniquely to a seed with $0<z,w'<S_0$. There are $5\,184$ seeds per projection.
At either endpoint of a free-coordinate interval the two limiting positions on
the sixth, scaled by $S_0$, are integers $l,u$. Its position in grid units is
$(w'l+zu)/S_0$. Subtract the free shift and difference the floors to count grid
points. Each translation adds $S_0$ times the corresponding limiting section
length. For a pencil residue the free index determines the other modulo $k$, so
the same count applies. Midpoint distance times $k$ obeys the same rule. At a
half-integral band midpoint the shifted point and cell midpoint lie on the same
side or the latter is at the break.

Consequently a deficit, defined as $k$ times the target less the sum of prices
over the free indices, is $a-b_1u-b_2v$ for translation counts $u,v$, with
$b_1,b_2\ge0$ by the endpoint tests. At fixed $k$ the sum $u+v$ is fixed, and
for $k\ge k_0$ is at least $m_0=\max(0,\ce{(k_0-k_{\rm seed})/S_0})$. For
$b_2\ge b_1$ sum
\[
       \big(a-b_2v-b_1\max(0,m_0-v)\big)_+
\]
over $v\ge0$, with the exchanged rule for $b_1>b_2$. The larger slope is
strictly positive whenever $a>0$. Group the alternatives by which slope is
larger, putting ties in the first group. For each summand within each group
maximise over listed masks, or sum over pencil slots. Add the two bounds, then
the seeds of each stride residue modulo 72 separately. In units of
$1/3\,317\,760$ the largest sums for $k_0=1,416$ are $371\,894\,659$ and
$211\,914\,454$. Thus the normalised costs are at most $113/k^2$ and
$64/k^2$ respectively.

For exceptional masks the axis endpoints allow step 18. The sum of $B_t+\delta$
over the free indices cannot increase under translation. The 324 seeds per axis
give respective bounds $15/4$ and $3/4$ for this sum. The cost is at most
$(15r+3c)/(4k)$. We can spend $e/40$ of the $e/8$ saved above, enough for
$k\ge416$. For smaller $k$ the remaining cost times $k^2$ is at most
$(75^2r+15^2c)/40\le117/8<15$ by completing squares. This leaves $e/10$ and
costs at most $b_k$, proving~\eqref{eq:moments} and
Theorem~\ref{thm:transport}.

\section{Symmetric border cancellation}\label{sec:border}
Suppose $m\ge T$. Retain $T$ queens of each colour, keeping the original
completion and its imbalance $j_0$. We prove local entry under either of the
following conditions for integral $d\ge1$.
\begin{equation}\label{eq:thresholds}
\begin{array}{ll}
 n=12k-2d, & k\ge173\,000d+43\,500j_0,\\
 n=12k+2d, & k\ge210\,000d+43\,500j_0 .
\end{array}
\end{equation}
Use the concentric comparison of Section~\ref{sec:geometry} with $N=12k$
(Figure~\ref{fig:border}A). Keep the physical line colours. Complete missing
lines arbitrarily for now, adding $d$ lines of each colour on each axis in the
minus case. Since the remainder is at most $28/48$ (Figure~\ref{fig:rounding}A)
and $7d^2/6\ge 2(28/48)$,
\begin{equation}\label{eq:floorcost}
                 2T\ge42k^2\pm14kd
\end{equation}
with the sign of $n-N$. The reference border cancels the linear term exactly.
We first choose an orientation, then bound the cost of departures
from this cancellation.

\subsection{Choosing the orientation}
The comparison imbalance $j'$ is at most $j_0$ for padding and $j_0+2d$ for
cropping. Temporarily balance each axis by recolouring a uniform subset of its
majority lines. At most $T$ retained queens of that colour lie on at least $6k$
such lines, so some choice loses at most $Tj'/(6k)$ queens in total.

For padding the deficit $42k^2-K_N$ after balancing is at most $(14d+7j_0/2)k$.
Cropping loses at most $24kd+2dj'+4d^2$ queens before balancing. Outside the
corners each removed line meets at most $6k$ plus the opposite imbalance in
eligible lines. Since $2d\le k$ gives $T/(6k)\le7k/2+2d$, \eqref{eq:floorcost}
bounds the resulting deficit by
\[
 (17d+7j_0/2)k+12d^2+4dj_0 .
\]
Under~\eqref{eq:thresholds} both deficits divided by $k^2$ are at most
$81/10^6$. Lemma~\ref{lem:orientation} applies. Restore the given colours and
assign added lines, if any, the reference colours in this orientation. Each
altered line affects only one residue, so each exception probability is at most
\[
 1232\cdot81/10^6+(j_0+2d)/k\le1/10 .
\]
Both boards have the same centre, so the symmetries preserve the comparison
and~\eqref{eq:signed} applies to the restored colours.

\subsection{Counting a border exactly}
Use $K_N,X,Y$ for the restored colours and set $A_0=12kX$, $B_0=kY$. When
cropping, keep the actual colour of sum $2N-1$ and let $t$ count removed axis
lines disagreeing with the extension of~\eqref{eq:quarter}. When padding put
$t=0$. Opposite reference strips balance each other, so $j'\le j_0+t$ and $0\le
t\le4d$. We claim
\begin{equation}\label{eq:border}
            42k^2-K_N+3kt\le(d+t)(A_0+B_0)+3d^2 .
\end{equation}

\paragraph{Padding.}
Of the $14kd$ reference agreements in Section~\ref{sec:geometry}, each changed
interior axis line can break at most $d$, since only one opposite strip has the
right colour. Each diagonal can also break at most $d$, since the four ranges
per pencil are disjoint and all lie in the 42 slots. Thus
$K_N\ge2T+14kd-d(A_0+B_0)$, giving~\eqref{eq:border}.

\paragraph{Cropping.}
The reference cost outside the corners is $14kd-d^2$. On correctly coloured
removed lines, interior axis changes add at most $dA_0$. With unchanged axes
the reference sum has the strip colour, so extra agreements require difference
errors in the disjoint ranges of the cropping table, adding at most $dB_0$.
Each of the $t$ wrong lines forfeits at least $3k$ reference agreements and can
gain at most $A_0+B_0$. Indeed, with the other axis unchanged a new candidate
has sum in $[0,2N)$ of the old reference colour and needs an active sum error.
Allowing all $4d^2$ corner cells gives
\[
 2T\le K_N+14kd+3d^2+(d+t)(A_0+B_0)-3kt ,
\]
which proves~\eqref{eq:border} also in this direction.

\subsection{Paying for the errors}
With exception probabilities at most $1/10$, the weaker assumption
$k\ge27\,100d+8700j_0$ suffices. Put $x=kX$, $c_0=d+t$. Then $k\lambda=j'$ and
$768(c_0+j')\le k$. Since $2\lambda\le1/270$,
multiplying~\eqref{eq:signed} by $k^2$ gives
\[
 x^2/9+k^2(M_1/768+Z)\le42k^2-K_N+64+(j')^2/4 .
\]
Each pencil error costs $c_0$ in~\eqref{eq:border}. Outside the end slot of
each half band the distance is at least one, offsetting $(c_0+j')/k$ since
$|\psi_i|,|\chi_i|\le1$. In an end slot $h$ of index $i$, let $y_h$ count
erroneous lines. Their contribution to $k^2M_1$ is at least $y_h^2/2$. Put
\[
 P_h=(-\psi_i\operatorname{sgn}\mu)_+,\quad
 Q_h=(-\chi_i\operatorname{sgn}\nu)_+,\quad
 w_h=k(|\mu|P_h+|\nu|Q_h).
\]
Completing squares and using the triangle inequality gives
\begin{align*}
 c_0 B_0-k^2(M_1/768+Z)
 &\le \sum_h\big((c_0+w_h)y_h-y_h^2/1536\big)\\
 &\le384\sum_h(c_0+w_h)^2\le(68c_0+\sqrt{831}\,j')^2 .
\end{align*}
Here $384\cdot12\le68^2$ and \texttt{transport/border.py} checks $384\sum
P_h^2\le704$, $384\sum Q_h^2\le831$ for either sign. Including $(j')^2/4$
increases the bound to at most $(68c_0+29j')^2$. Combine with~\eqref{eq:border}
and $j'\le j_0+t$ to obtain
\[
 x^2/9+3kt\le64+3d^2+12(d+t)x+(68d+29j_0+97t)^2 .
\]
For $x\ge x_0=270d+87j_0$ the left side minus the right is nondecreasing in
$x$, since $x_0\ge54(d+t)$. At $x=x_0$ the increase on the
right over $t=0$ is at most
\[
 t\big(12x_0+97(136d+58j_0+388d)\big)\le3kt .
\]
At $t=0$ and $x=x_0$ the left side already exceeds the right by
expansion, since $d\ge1$. Thus $x<x_0$.

Returning to side $n$ shifts each quarter switch by $d/2$, fixes the middle
switches and adds at most $4d$ lines. Thus
\[
 E\le12x+5d<3245d+1044j_0\le n/100 .
\]
Theorem~\ref{thm:local} now applies. Taking the nearest multiple of twelve,
with the minus sign for $d=3$, gives~\eqref{eq:thresholds} from
$n\ge6\,228\,000+522\,000j_0$ in all five nonzero residues.

For $n=12k$ the same balancing argument applies with $d=0$ since
$k\ge519\,000+43\,500j_0$ and $T=21k^2$. There is no border and $K_N\ge2T$.
With $d=t=0$ the moment estimate gives $x^2/9\le64+(29j_0)^2$. Hence
$E=12x\le288+1044j_0\le n/100$. This completes the proof of
Theorem~\ref{thm:restrictions}.

\section{Verification and scope}\label{sec:verification}
The manuscript, catalogue and proof files are available at
\begin{center}
\url{https://github.com/jasondavies/peaceable-queens-even}
\end{center}
Section~\ref{sec:global} takes the stated finite results of Paper~I as inputs.
The local theorem and both parts of Theorem~\ref{thm:restrictions} are
independent of those inputs. No files from~\cite{DensityCode} are needed for
the computations. For each calculation the table gives the directory of
external checks under \texttt{code/}, the file under \texttt{lean/} and one
example of a Lean deduction. Each file uses its stem as namespace.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Calculation & Finite checks & Lean file & Example\\\midrule
Constructions and census & \texttt{catalogue/} & \texttt{Local.lean} & \texttt{placements}\\
Clipping and rounding & \texttt{local/} & \texttt{Local.lean} & \texttt{shortPrefix}\\
Entry (border tests) & \texttt{transport/} & \texttt{Global.lean} & \texttt{sharpGuard}\\
Occupied area & \texttt{catalogue/} & \texttt{Global.lean} & \texttt{envelope}\\
Half rows & \texttt{half/} & \texttt{HalfRows.lean} & \texttt{cubicBound}\\
Shared diagonals & \texttt{orientation/} & \texttt{Orientation.lean} & \texttt{globalBalanced}\\
Twelve triangles & \texttt{transport/} & \texttt{Transport.lean} & \texttt{longGrid}\\
Border cancellation & \texttt{transport/} & \texttt{Transport.lean} & \texttt{cap}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reproduction.}
From the repository root run \texttt{python3 -B code/verify.py fast} for a
short audit or replace \texttt{fast} by \texttt{verify} for the full replay.
Both modes check the SHA-256 manifest (including the sources and PDF),
then the Lean proofs, symbolic catalogue and graph potentials. The short
audit samples the larger searches, using stored results for most unbalanced
panels and the recorded list of close comparisons. The full replay regenerates
these data and checks every even side from 12 through 742 by direct enumeration
and polygon clipping. Both modes use one thread. See
\texttt{code/README.md} for details.

The C++17 checks run with the undefined behaviour sanitiser in fatal mode. The
five Lean files use only the built-in library. The script
\texttt{lean/proof\_audit.py} treats warnings as errors and runs
\texttt{\#print axioms} on all 378 declarations.
The only permitted axiom dependencies are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Two questions.}
Does $a(n)=\fl{7n^2/48}$ hold for every even $n$? For each even residue,
what is the first side from which the corresponding count in
Table~\ref{tab:counts} is always exact?

\paragraph{Acknowledgements.}
We thank the contributors to OEIS~A250000 and A308632 for the
computational record, particularly R.~Pratt and P.~Tabatabai, and
acknowledge S.~Ainley and B.~Jubin for the construction that motivates
the local analysis.

\paragraph{Declaration of AI use.}
The author initiated and directed the research. OpenAI Codex, using
GPT-6.3-Astra, contributed to the mathematical arguments, the design
and implementation of the certificates and their verifiers, the Lean
proofs, and the drafting and revision of this paper.

\end{document}